\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[margin=1.22in,top=1.12in,bottom=1.13in]{geometry}
\usepackage[final]{microtype}
\usepackage{xcolor}
\definecolor{ink}{rgb}{0.04,0.17,0.31}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Long height ranges and sharp exceptional counts for congruent elliptic curves},pdfauthor={},pdfsubject={Arithmetic geometry and modular curves}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[2]
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathfrak H}
\newcommand{\GQ}{G_{\Q}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Fp}{\F_p}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PGL}{\operatorname{PGL}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\sfpart}{\operatorname{sf}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\cO}{\mathcal O}

\newcommand{\cE}{\mathcal E}
\newcommand{\cX}{\mathcal X}
\newcommand{\Jexc}{\mathcal J}
\newcommand{\Bexc}{\mathcal B}
\newcommand{\ep}{\varepsilon}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\begin{document}
\begin{center}
{\LARGE\bfseries Long height ranges and sharp exceptional counts for congruent elliptic curves\par}
\end{center}

\begin{abstract}
How many rational elliptic curves have a distinct partner with the
same projective representation on prime torsion?  We count the first
invariant, allowing all primes above \(17\) and all quadratic twists
simultaneously.  Among rational \(j\)-invariants of height at most
\(X\), the exceptional count is of order \(X^{2/3}\) for partners of
height at most \(X^{59}\).  Even at partner height \(X^{700}\) the
count is \(O(X^{1.99})\).  For integral short equations in the box
\(|a|^3,|b|^2\le X\) the sharp count is of order \(X^{1/2}\) up to
partner height \(X^{28}\).  The integral count saves a factor \(X^{1/100}\) over the box
size even up to partner height \(X^{98}\). The same estimates
hold for linear congruence with a partner outside the rational isomorphism class.
Rational two-isogenies give the lower bounds.  Assuming the rational
\(abc\) inequality, both sharp estimates hold without a partner
height restriction.

The proof uses torsion sums on the modular diagonal quotient,
determinants at two auxiliary primes, and a rigidity theorem for
quadratic rational projections.  Counting integral equations also
requires a weighted estimate for square divisors of binary cubics.
\end{abstract}

\tableofcontents

\section{Two ways of counting the first curve}\label{intro}
\subsection{Congruence and the exceptional sets}
Take \(X\ge2\) throughout, with all estimates understood as
\(X\to\infty\). Let \(H(c/d)=\max(|c|,d)\) for relatively prime integers \(c,d\)
with \(d>0\), and put \(h=\log H\).  All logarithms are natural.
For an elliptic curve \(E\) over \(\Q\), write \(E[p]\) for its
geometric \(p\)-torsion with the action of
\(\GQ=\Gal(\Qbar/\Q)\).  We use two comparisons.

\begin{itemize}
\item A \emph{linear congruence} between \(E\) and \(E'\) is a
\(\GQ\)-equivariant linear isomorphism \(E[p]\to E'[p]\).
\item A \emph{projective congruence} is a \(\GQ\)-fixed element of
\[
 \operatorname{Isom}_{\Fp}(E[p],E'[p])/\Fp^\times .
\]
Thus the projective representations have to be conjugate over
\(\Fp\).  We specify the projective class of a linear map.
\end{itemize}

Write \(\cE_{\rm pr}(E,Y)\) for the condition that some prime
\(p\ge19\) and some \(E'/\Q\) with \(H(j(E'))\le Y\) give a
projective congruence with \(j(E')\ne j(E)\).  Write
\(\cE_{\rm lin}(E,Y)\) for the condition with a linear congruence and
\(E'\not\simeq_{\Q}E\).  Allow \(Y=\infty\) by dropping the height
condition.  In both definitions the partner may depend on the prime.

For \(\ast\in\{{\rm pr},{\rm lin}\}\) let \(\Jexc_\ast(X,Y)\) be
the set of rational numbers \(j\) of height at most \(X\) for which
there exists some \(E/\Q\) of invariant \(j\) satisfying
\(\cE_\ast(E,Y)\).  Each first invariant counts once, even if
infinitely many twists witness the condition.  Put
\[
 \mathcal W(X)=
 \{(a,b)\in\Z^2: |a|^3,|b|^2\le X,\quad 4a^3+27b^2\ne0\}.
\]
Here and below \(\mathcal W\) denotes the box of
integral equations, including all nonminimal presentations.  Define
\[
 \Bexc_\ast(X,Y)=\{(a,b)\in\mathcal W(X):
        \cE_\ast(E_{a,b},Y)\},\qquad
 E_{a,b}\colon y^2=x^3+ax+b .
\]
A subscript \(\cup\) will denote the union of the two sets in either
model.  The ambient counts are of orders \(X^2\) and \(X^{5/6}\),
respectively.

\begin{mainthm}[Sharp exceptional counts]\label{sharp}
For each of the subscripts \({\rm pr},{\rm lin},\cup\) we have
\begin{align}
 \#\Jexc_\ast(X,X^{59})&\asymp X^{2/3},\label{jsharp}\\
 \#\Bexc_\ast(X,X^{28})&\asymp X^{1/2}.\label{bsharp}
\end{align}
Assume the rational \(abc\) inequality of
Section~\ref{abc}. Then the same estimates hold with
the second argument replaced by \(\infty\).
\end{mainthm}

\begin{mainthm}[Longer height ranges]\label{long}
Unconditionally,
\[
 \#\Jexc_\cup(X,X^{700})\ll X^{199/100},
 \qquad
 \#\Bexc_\cup(X,X^{98})\ll X^{5/6-1/100}.
\]
The exceptions are simultaneous for all primes \(p>17\).
\end{mainthm}

Outside the first exceptional set every rational model at the
invariant has the stated rigidity, regardless of the size of its
coefficients.  The two upper bounds for the integral box also hold
when one counts only minimal short equations. We will give lower
bounds even after imposing minimality at every prime at least five.

The question behind these estimates is the Frey--Mazur conjecture.
In its usual formulation a linear congruence at a prime above \(17\)
should force a rational \emph{isogeny}.  Our exceptional sets include
many pairs allowed by that prediction.  For example, the quotient by
a rational subgroup of order two gives a linear congruence at every
odd prime and usually changes the invariant.  It is this example
which makes both powers on the right in Theorem~\ref{sharp}
unimprovable.  The estimates give no exclusion for a specified first
curve, even if the bound for the height of a possible partner is
allowed to grow.

\subsection{Earlier results and the scope of the comparison}
The surfaces relevant to the problem are quotients of two copies
of a modular curve by a diagonal action, twisted by an automorphism.
Kani and Schanz studied the geometry of diagonal quotients
\cite{KS}.  Fisher's explicit description at level \(17\)
\cite{Fisher} illustrates the importance of retaining both square
classes of the pairing multiplier. At the next primes one can ask
for triviality at a particular first curve. For an example at level
\(23\), see Studnia \cite{Studnia}. These questions concern more
than the number of first coordinates of points of bounded height.

Bakker and Tsimerman \cite{BT} prove a uniform theorem over complex
curves of bounded gonality.  We will use it when the level varies,
on the normalizations of plane curves of bounded degree.  It does
not make the lower cutoff \(19\) available on all those curves.
In particular, when the prime is fixed we must analyze low-degree
projections of curves on the surface itself.  The degree two case
will require an explicit argument with short elements of subgroups
of the modular group. For a different function field result for
semistable curves see Sajadi \cite{Sajadi}.

The immediate comparison over \(\Q\) is Pineda Montoya
\cite[Theorems G and H]{PM}.  His Theorem G, with the prime range
starting at \(19\), gives a common exceptional set of size
\[
 O_{\delta,\ep}(X^{2-\delta/7+\ep})
 \quad\text{at partner height}\quad X^{133/45-\delta}
 \quad(0<\delta\le1).
\]
In particular, the first height, the quantifier over twists and the
two forms of the comparison are the same as in the first part of
Theorem~\ref{long}. We obtain a much longer second range by retaining
the relative position of the torsion lines in addition to the two
invariants.  Our conditional removal of the second height uses the
local multiplicities underlying the radical estimate of
\cite{PM}. Conditional bounds on the prime in the full isogeny
problem, as in Zhang and Yang \cite{ZY}, concern a different
quantifier.  All arguments for finite partner heights in this paper
are independent of any conjectural height inequality.

Counting curves with prescribed isogenies is well developed. See,
for instance, Harron and Snowden \cite{HS} for prescribed torsion,
Pizzo, Pomerance and Voight \cite{PPV} for isogenies of degree three,
and Boggess and Sankar \cite{BS} for several small degrees.  In our
integral count the difficulty is that a curve left over from a
determinant calculation need not be presented as a modular curve
for a known isogeny. We must control the number of short equations
above the image of \emph{every} fixed rational function of degree
at least three. The difficult degree for this purpose is three.

\subsection{What enters the proof}
We record the main geometric and arithmetic steps, including the
losses in the height exponents.  Normalize the two invariants by
\[
             t=j(E)/1728,\qquad s=j(E')/1728.
\]
Off the special values \(0,1\), a projective congruence yields an
extra rational number \(z\). It is a sum of products of power sums
of torsion coordinates on matched lines. It has two useful properties.
Its logarithmic height grows at most linearly in
\(1+h(t)+h(s)+\log p\), and the field generated over the parameter
plane by a suitable choice of \(z\) has degree
\[
                       R=p(p^2-1)/2.
\]
The first assertion requires estimates uniform even at complex
parameters tending to the discriminant.  The second assertion
comes from the irreducible augmentation representation on the
\(p+1\) lines.

For nonisogenous pairs, the isogeny theorem of Masser and
W\"ustholz \cite{MW} in the form of Gaudron and R\'emond
\cite{GR} puts \(p\) in a range polynomial in \(\log X\). The
height bound for \(z\) and the dependence on \(p\) in a norm
polynomial then let us combine the determinant method
\cite{HB} with the projective curve estimate of Castryck, Cluckers,
Dittmann and Nguyen \cite{CCDN}. See also Binyamini, Cluckers
and Novikov \cite{BCN} on the dependence on the degree.  A second choice of the power sums handles
individual plane components. These arguments will prove the
following estimate, where \emph{geometrically isogenous} means
isogenous over \(\Qbar\).

\begin{mainthm}[Varying levels]\label{large}
Fix positive real numbers \(A,B,\ep\). There is a constant
\(p_0=p_0(A,B,\ep)\) such that the number of triples \((p,t,s)\)
with
\[
 p_0<p\le(\log X)^A,\quad H(t),H(s)\le X^B,\quad
 t,s\in\Q\setminus\{0,1\}
\]
admitting a projective congruence between curves which are not
geometrically isogenous is \(O_{A,B,\ep}(X^\ep)\).
\end{mainthm}

Here the congruence itself is not counted. In particular, the
constant \(p_0\) is allowed to depend on \(\ep\).  A different
torsion sum on the diagonal will detect quadratic self-twists,
uniformly starting at \(p=13\).

For the remaining primes the determinant construction has two
scales.  Consider the rectangle
\[
             H(t)\ll X^\lambda,\qquad H(s)\ll X^\beta .
\]
An auxiliary prime of size \(X^u\) suffices to force an equation
on each of \(O(X^{2u})\) residue classes, provided
\(u^2>\lambda\beta/760\). The integer \(760\) comes from the
order of \(\PSL_2(\F_{19})\) and the sum of the degrees of the
initial monomials in two variables.  We next cut the resulting
plane curves at primes of size \(X^v\).  The original prime still
divides these new determinants.  The condition for this step is
\(u+16v>2\lambda\), where \(16\) is a lower bound for the gonality
of the full-level curve.  The output is a set of
\(O(X^{2u+v})\) first parameters, along with images from a fixed
finite list of covers.  This list is independent of \(X\) and
the auxiliary primes.

A genus-zero cover of degree two would give too many parameters
in both counts. We exclude it by proving the next rigidity statement.
For a function field we use projective congruence in the same sense
as above with its absolute Galois group.

\begin{mainthm}[Quadratic projections]\label{quadratic}
Let \(p\ge19\) be prime and \(t,s\in\C(z)\) nonconstant. If
\(\deg t=2\) and the elliptic curves with invariants \(1728t,1728s\)
have projectively congruent \(p\)-torsion over \(\C(z)\), then
\(s=t\).
\end{mainthm}

The absence of quadratic projections leaves cubic maps. On the
\(j\)-line the contribution of any fixed cubic map is already
\(O(X^{2/3})\) by height functoriality. On the integral box we
must count the preimages of a rational value under
\((a,b)\mapsto b^2/a^3\). The comparison of two primitive directions
modulo a square divisor of a binary cubic will supply the required
saving. We will also keep the weight of a first parameter of height
\(Y\), which costs \(O((X/Y)^{1/6})\) equations. Applying the
two-scale estimate separately to finitely many ranges of \(Y\)
gives the exponent \(28\).

The large-prime estimate also gives a lifting result. Outside
\(O_\ep(X^\ep)\) first invariants, every linear congruence
with a partner in a prescribed polynomial height range is
induced by a rational isogeny once the prime exceeds a cutoff
depending on the range and \(\ep\). See Corollary~\ref{liftingclaim}.

The geometric arguments use only established results about curves,
abelian varieties and finite groups.  They include no assumption on
the distribution of rational points on a surface of general type.
The constants need not be effective. In particular the genus
at least two cases use Faltings' finiteness theorem \cite{Faltings}.

\subsection{Conventions}
All implied constants can depend on fixed height exponents,
fixed maps and the constants in the input height bounds.
Dependence on a prime is allowed only in an argument explicitly
restricted to finitely many primes.  In the determinant arguments \(p\) denotes the level and
\(\ell\) an auxiliary prime.
Write \(U=\A^1\setminus\{0,1\}\).  The degree over a coordinate
means the degree of the induced extension on the smooth projective
model. The degree of a plane curve always means its projective
degree in the plane. A line of \(E[p]\) is a subgroup of order
\(p\). All group actions on torsion lines use the projectivization
of a two-dimensional linear representation.

\section{Projective torsion and the size of the prime}\label{arithmetic}

\subsection{The family and its twists}
We work on \(U\) with the elliptic scheme
\begin{equation}\label{universal}
  E_t\colon y^2=x^3-3t(t-1)x-2t(t-1)^2.
\end{equation}
For a short equation with coefficients \(a,b\),
\[
  j=1728\frac{4a^3}{4a^3+27b^2},
  \qquad \Delta=-16(4a^3+27b^2).
\]
Substitution in \eqref{universal} gives
\(\Delta=1728t^2(t-1)^3\), \(j=1728t\).  These formulas give
a smooth family over \(\Z[1/6,t,1/t,1/(t-1)]\).  Nonzero
rational scalings by a fixed constant change heights by bounded
factors, so a condition on \(H(j)\) can be used as a condition
on \(H(t)\) in our upper bounds.

Over a field of characteristic zero, all curves with a given
\(t\) in \(U\) are quadratic twists of each other. Indeed their
geometric isomorphisms form a torsor under the two signs. In
terms of the Galois action a quadratic twist tensors the linear
representation with a sign character and preserves the projective
representation.  The exceptional invariants \(0\) and \(1728\)
require separate treatment.

\begin{lem}\label{twist}
Let \(E_1,E_2\) be elliptic curves over a field of characteristic
zero, and let \(p\) be odd.  A projective congruence induces a
linear congruence after a quadratic twist, possibly trivial, of
the second curve. The assertion holds without conditions on the
invariants.
\end{lem}
\begin{proof}
Choose a linear representative \(M\) of the projective map.
For every Galois element \(\sigma\) there is a scalar
\(\chi(\sigma)\) such that
\[
        \rho_2(\sigma)M\rho_1(\sigma)^{-1}
                    =\chi(\sigma)M .
\]
The scalars form a continuous character. Both determinants are
the cyclotomic character by the Weil pairing
\cite[Chapter III]{Silverman}.  Consequently \(\chi^2=1\).
Twisting by this character gives the assertion, using the central
automorphisms \(1,-1\) even at the two special invariants.
\end{proof}

In particular, for a pair of distinct rational invariants the
existence of a projective congruence for some models implies the
existence of a linear congruence at the same prime for suitable
models. This statement does not identify the rational isomorphism
classes of the original curves. To count linear congruences we
will also need to exclude a linear isomorphism to a nontrivial
twist at the \emph{same} invariant.

\subsection{A bounded-degree form of the isogeny estimate}
We state explicitly the consequence of the isogeny theorem used
below. For abelian varieties of dimension two over a field \(K\)
of degree at most two over \(\Q\), if \(B\) is \(K\)-isogenous
to \(A\), there exists an isogeny
\begin{equation}\label{back}
           B\longrightarrow A
        \quad\text{of degree at most}\quad
           C\max(1,h_F(A))^C .
\end{equation}
Here \(h_F\) is the stable Faltings height in a fixed normalization.
This follows from \cite[Th\'eor\`eme 1.4]{GR}, which gives the
two directions with a bound in terms of one abelian variety.
A dimension-dependent adjustment of the height convention changes
only \(C\).  What matters in \eqref{back} is that the height on
the right belongs to \(A\). We shall take \(B\) to be a quotient
depending on the unknown prime.

For elliptic curves \(E_i\) the estimate needed on the product is
\begin{equation}\label{heightproduct}
     h_F(E_1\times E_2)
           \ll 1+h(j(E_1))+h(j(E_2)).
\end{equation}
Indeed the height is additive on products by the determinant of
invariant differentials.  The upper bound for each curve follows
from the comparison of stable height and invariant height,
for example \cite[Section 3]{Pazuki}.  To see why the archimedean
correction in that comparison is harmless in this direction,
choose periods in the standard fundamental domain. The modified
height there adds to the stable height an average of constant
multiples of the logarithms of the imaginary parts of the
parameters. Those imaginary parts are bounded below by
\(\sqrt3/2\). All these estimates are unchanged after a quadratic
twist. No condition on the discriminant of a chosen model is needed.

\begin{prop}\label{primebound}
For elliptic curves \(E,E'\) over \(\Q\) which are not geometrically
isogenous, a projective congruence at \(p\ge3\) implies
\[
                  p\ll(1+h(j(E))+h(j(E')))^C
\]
for an absolute \(C\). The same estimate holds for a linear
congruence if the curves are not \(\Q\)-isogenous.
\end{prop}
\begin{proof}
In the projective case twist the partner by Lemma~\ref{twist}.
It remains outside the geometric isogeny class.  Now there is a
linear congruence \(\phi\) and no rational isogeny. Write
\(A=E\times E'\), using the twisted curve if appropriate.
The graph
\[
                  \Gamma_\phi=\{(P,\phi P):P\in E[p]\}
\]
is a rational subgroup of order \(p^2\). Form \(B=A/\Gamma_\phi\).
Let \(u:B\to A\) be as in \eqref{back}, and compose \(u\) with
the quotient.

An elliptic curve over \(\Q\) has rational endomorphism ring
\(\Z\).  For instance, the action on the one-dimensional space of
invariant differentials embeds this ring in \(\Q\), and an
endomorphism is integral over \(\Z\).  The off-diagonal rational
Hom groups vanish, since a nonzero homomorphism of elliptic curves
is an isogeny. The composite is therefore
\(([m],[n])\) for two nonzero integers. Both are divisible by
\(p\), since the graph projects onto both torsion groups.
Comparison of degrees gives
\[
                      p^2\deg u=m^2 n^2\ge p^4.
\]
Apply \eqref{back} and \eqref{heightproduct}.
\end{proof}

\subsection{A diagonal variant}
For a non-CM curve a nonscalar projective symmetry can also be
bounded by the same isogeny estimate. We state it for a general
projective symmetry and will apply it to involutions.

\begin{lem}\label{symprime}
Let \(E/\Q\) have no complex multiplication and suppose that the
projective image on \(E[p]\) has nontrivial centralizer in
\(\PGL(E[p])\). Then \(p\ll(1+h(j(E)))^C\).
\end{lem}
\begin{proof}
Let \(M\) be a nonscalar representative of a centralizing class.
The determinant argument in Lemma~\ref{twist} gives a field
\(K/\Q\) of degree at most two over which \(M\) commutes with
Galois.  Apply \eqref{back} over \(K\) to
\(A=E^2\) and \(B=A/\Gamma_M\).  The composite is now an
integer matrix since \(\End_{\Qbar}(E)=\Z\).
For each row \((a,b)\) the relation on the graph reads
\[
                      aI+bM=0\quad\text{on } E[p].
\]
Linear independence forces \(p\mid a,b\). The endomorphism thus
factors through multiplication by \(p\) on \(A\), of degree
\(p^4\).  The quotient has degree \(p^2\), so again the isogeny
back has degree at least \(p^2\).
\end{proof}

The logarithm in the prime bounds is essential to their use in
the counting argument.  For any fixed powers of \(X\) bounding
the two heights, all the primes in Proposition~\ref{primebound}
are bounded by a fixed power of \(\log X\) for sufficiently large
\(X\). Thus a polynomial factor in \(p\) can be absorbed in an
arbitrarily small power of \(X\).  In contrast, a bound for the
degree of an auxiliary plane curve which grew exponentially in the
level would not suffice.

\section{The modular cover of the parameter plane}\label{modular}
\subsection{The two components}
Throughout the geometric part let \(p\ge 13\) be prime. Put
\[
       G=\PSL_2(\Fp),\quad \widetilde G=\PGL_2(\Fp),
       \qquad R=|G|=\frac{p(p^2-1)}2 .
\]
We recall a few facts from the analytic theory of modular curves
\cite[Chapters 1--2]{DS}.  Write \(Y=X(p)_{\C}\) for a connected
full-level curve, with the Weil pairing of the basis fixed.  The
map \(Y\to\PP^1_t\) is a Galois covering with group \(G\), branched
precisely at \(0,1,\infty\) with indices \(3,2,p\), respectively.
In particular, with \(\alpha_p=1/6-1/p\),
\begin{equation}\label{genus}
                   2g(Y)-2=R\alpha_p .
\end{equation}
One can obtain the group by reducing the modular group
\(\PSL_2(\Z)\) modulo \(p\).  Reduction is surjective because the
elementary unipotents generate \(\SL_2(\Fp)\). The elliptic points
of orders three and two map to \(0,1\) in our normalization.
The translation at the cusp has order \(p\) modulo level.
The pullback of the analytic family of tori to \(U(\C)\) can have a
sign ambiguity in the choice of a basis for the lattice.  Since
this ambiguity acts trivially on the projective frame, the
projective monodromy of \eqref{universal} is exactly the one
just described.  Equivalently, the cover of projective symplectic
frames, with fixed pairing for representative bases and simultaneous
negation identified, is the restriction of \(Y\) to \(U\).

Over \(U\times U\) let \(\cX_p\) be the finite \'etale scheme of
projective linear identifications of the two torsion groups. It
is obtained from the scheme of linear identifications by quotienting
by the free scalar action.  The multiplier of the alternating
Weil pairing is in \(\Fp^\times\), since both pairings have target
\(\mu_p\). Its square class is well defined on projective labels
and fixed by Galois. In particular the two resulting open and
closed subschemes are defined over \(\Q\).

Over \(\C\) the monodromy on the two factors is the full product
\(G\times G\), as follows by varying the parameters separately.
After choosing symplectic reference bases, the action on
\(\widetilde G\) is
\begin{equation}\label{labelaction}
                   (g_1,g_2)\phi=g_2\phi g_1^{-1}.
\end{equation}
It has two orbits, the two multiplier classes, each of size \(R\).
Thus each subscheme is geometrically connected. The stabilizer of
a label is the twisted diagonal
\[
          \{(g,\phi g\phi^{-1}):g\in G\}.
\]
This gives the description by a quotient of \(Y\times Y\) over
the open plane. We will use its projective compactification only
to pull back curves. All point counts and all specializations of
torsion functions take place over \(U^2\). In particular we will
never infer a rational label from a rational point at a quotient
singularity.

\subsection{Some elementary group theory}
We give the details needed about these permutation actions. We
use the classical simplicity of \(\PSL_2(\Fp)\) for \(p\ge5\)
\cite{DixonMortimer}.

\begin{lem}\label{groupfacts}
The following assertions hold.
\begin{enumerate}
\item Every proper subgroup of \(G\) has index at least \(p\).
\item The diagonal, and hence any twisted diagonal as in
\eqref{labelaction}, is a maximal proper subgroup of \(G\times G\).
\item Every automorphism of \(G\) comes from conjugation by an
element of \(\widetilde G\). The centralizer of \(G\) in \(\widetilde G\) is trivial.
\item In the permutation representation on
\(\mathcal L=\PP^1(\Fp)\) over an algebraically closed field of
characteristic zero, the subspace of vectors with sum zero is
irreducible.
\end{enumerate}
\end{lem}
\begin{proof}
For (1), the action on the cosets of a proper subgroup is faithful
by simplicity. A symmetric group of degree less than \(p\) has
order prime to \(p\).  For (2) a subgroup containing the diagonal
and an element off it also contains \((1,g)\) for some nonidentity
\(g\). By conjugation it contains \(1\times G\).

For (3), the Sylow \(p\)-subgroups are the translation groups fixing
the respective points of the projective line. The translations at
infinity are a Sylow subgroup since \(p\) divides \(R\) only once.
Its normalizer is precisely the stabilizer of infinity, by the
unique fixed point and the affine action there. Conjugation thus
identifies the action on Sylow subgroups with the usual faithful
permutation action.  Every automorphism gives a normalizing
permutation in this action. Compose with the action of a fractional
linear transformation so that the permutation fixes
\(\infty,0,1\). It still normalizes the translations at infinity.
Its value at zero and its conjugation on translation by one force
it to fix all \(\Fp\), since this translation generates the
additive group. A projective transformation centralizing \(G\)
has to preserve the unique fixed point of each Sylow subgroup,
so is trivial.

Finally the action on the projective line is doubly transitive.
The matrices commuting with it have one constant entry on the
diagonal and one constant entry off it, so the endomorphism
algebra is two-dimensional. The constants give a single trivial
summand. Semisimplicity of representations of a finite group in
characteristic zero gives (4).
\end{proof}

\subsection{What survives a base change}
Let \(T\) be an irreducible complex plane curve meeting \(U^2\).
After passing to a smooth open of the normalization, denote the
joint projective monodromy by \(H\le G\times G\), choosing one base
point and reference frames. If the degree of the first projection
is \(e\ge1\) and \(e<p\), the first projection of \(H\) is \(G\).
In fact base change by an extension of function fields of degree
\(e\) decreases the Galois group of a finite Galois cover by an
index at most \(e\), as seen by taking the compositum. Use
Lemma~\ref{groupfacts}(1).

\begin{lem}\label{goursat}
Under this degree hypothesis let \(H_2\) be the second projection
of \(H\). Then either \(H=G\times H_2\), or \(H_2=G\) and the
two torsion groups admit a projective congruence over \(\C(T)\).
\end{lem}
\begin{proof}
The subgroup of \(g\) with \((g,1)\in H\) is normal in \(G\).
If it is \(G\) the first case holds. Otherwise it is trivial,
so the second projection identifies \(H\) with \(H_2\). This group
surjects onto \(G\), forcing \(H_2=G\). The subgroup \(H\) is a
graph of an automorphism. By Lemma~\ref{groupfacts}(3) this graph
is the stabilizer of a projective label under \eqref{labelaction}.
A label fixed by monodromy is a section at the generic point.
\end{proof}

If the second projection is constant its geometric monodromy is
trivial, so only the product case is possible. The same conclusions
with the projections exchanged will also be used.

\section{Power sums on matched lines}\label{torsion}
\subsection{Separating the lines}
For \(D\) a line in the geometric \(p\)-torsion of \eqref{universal}
put
\[
        U_{a,D}(t)=\sum_{P\in D\setminus\{0\}}x(P)^a,
                   \qquad 1\le a\le3 .
\]
At a point of \(\cX_p\) with projective label \(\phi\), set
\begin{equation}\label{torsionsum}
        z_{a,b}(t,s,\phi)
                =\sum_D U_{a,D}(t)\,U_{b,\phi D}(s),
                \qquad 1\le a,b\le3 .
\end{equation}
Only the image line occurs here. Changing the representative of
\(\phi\) by a scalar has no effect. In particular rational labels
give rational values, even when every line in the sum has a large
field of definition. These functions are regular on \(\cX_p\),
since the nonzero torsion sections over a splitting cover avoid
the point at infinity and the sums descend.

\begin{lem}\label{nonconstant}
For \(p\ge19\) and every geometric \(t\in U\) in characteristic
zero, at least one of the three vectors \( (U_{a,D}(t))_D \)
is nonconstant.
\end{lem}
\begin{proof}
For a short equation \(y^2=x^3+Ax+B\) and a subgroup of odd
order, V\'elu's formulas \cite{Velu} give a short equation of
the quotient. Its coefficients are
\begin{align*}
 A_D&=A-5\sum_{P\in D\setminus\{0\}}\left(3x(P)^2+A\right),\\
 B_D&=B-7\sum_{P\in D\setminus\{0\}}
              \left(5x(P)^3+3Ax(P)+2B\right).
\end{align*}
See also \cite[Section 5]{Pazuki}. If all three vectors were
constant, all \(p+1\) quotients would therefore have the same
equation. We would have \(p+1\) distinct degree-\(p\) isogenies
to one curve, distinguished by their kernels. Composing on the
left with the dual of one fixed such isogeny gives \(p+1\) distinct
endomorphisms of degree \(p^2\).  Indeed the difference of two
maps with the same composite would have finite image and vanish.

In characteristic zero the endomorphism ring is either \(\Z\)
or an order in an imaginary quadratic field
\cite[Chapter III]{Silverman}. In the former case there are at
most two possibilities. In the latter, pass to the maximal order,
where a degree-\(p^2\) endomorphism gives an element of norm \(p^2\).
At most three ideals have this norm, by factoring \(p\), and each
has at most six generators. Thus \(p+1\le18\), a contradiction.
\end{proof}

The advantage of pointwise nonconstancy will appear on horizontal
and vertical curves. At a special value, the first of the three
vectors alone might not be a good choice. We may always make a
fresh choice at the generic point of a new curve.

\subsection{Uniform archimedean control}
\begin{lem}\label{arch}
On a smooth short complex Weierstrass equation with
\(|A|,|B|\le M\), every nonzero \(p\)-torsion point satisfies
\[
                       |x(P)|\le C_M p^2.
\]
No lower bound on the absolute discriminant is required.
\end{lem}
\begin{proof}
Use \(w=-x/y\) and \(v=-1/y\) at infinity. The equation is
\[
                v=w^3+Awv^2+Bv^3 .
\]
On the compact coefficient polydisc, including singular equations,
the derivative of the defining equation in \(v\) at \(w=v=0\)
is one. The analytic implicit function theorem with parameters
gives the branch through the origin on a disc of radius bounded
below in terms of \(M\). The expansions
\[
          v=w^3(1+O_M(w^4)),\quad
          x=w^{-2}(1+O_M(w^4)),\quad
          \frac{dx}{2y}=(1+O_M(w^4))\,dw
\]
are uniform, by shrinking the disc. These uniformity statements
also follow by choosing finitely many parameter neighborhoods
and using uniqueness of the germ on overlaps. In particular
\[
                z=\int_0^w \frac{dx}{2y}
\]
is a coordinate with a single-valued inverse on a disc
\(|z|<c_M\), uniformly in the coefficients. For example, shrink
the \(w\)-disc until the derivative differs from one in modulus
by less than \(1/2\), then use injectivity on a convex disc and
the argument principle on a smaller circle.

Let \(P(z)\) be this local inverse with values in the smooth
curve, so \(P(0)\) is the origin. Since the invariant differential
pulls back under multiplication by \(p\) to \(p\) times itself,
\[
                         [p]P(z)=P(pz)
\]
holds near zero. Both sides are holomorphic as maps to the
projective curve throughout \(|z|<c_M/p\), so the identity holds
on that disc. It excludes any nonzero \(p\)-torsion there.
For \(|x|\) sufficiently large in terms of \(M\), the equation
gives \(|y|\asymp |x|^{3/2}\), hence \(|w|\ll|x|^{-1/2}\) and
\(|v|\ll |x|^{-3/2}\). This lies on the chosen branch and
\(|z|\ll_M|x|^{-1/2}\). The assertion follows by exclusion from
the smaller disc.
\end{proof}

Applying the coordinate change \(x=Lx_0,\ y=L^{3/2}y_0\)
with \(L=\max(1,|t|)\) bounds both new coefficients in
\eqref{universal}. Hence
\begin{equation}\label{xbound}
             |x(P)|\ll p^2\max(1,|t|).
\end{equation}
This argument uses a local disc at the origin and does not
require a uniform lower bound on a period of a degenerating
family.

\subsection{Denominators and elimination}
For \(t=c/e\) in lowest terms let \(x_*=e x\). Scaling the
\(y\)-coordinate by \(e^{3/2}\) gives a short equation with
coefficients \(-3c(c-e)\) and \(-2c(c-e)^2\). Its odd division
polynomial for \(p\) has coefficients in \(\Z\) and leading
coefficient \(p\) in \(x_*\)
\cite[Chapter III]{Silverman}. A root of an integer polynomial
with leading coefficient \(p\), multiplied by \(p\), is an
algebraic integer. Thus \(pe\,x(P)\) is integral.

If \(s=c'/e'\) is the other parameter, the integer
\((pe)^a(pe')^b\) clears the denominator of any rational
\(z_{a,b}\). Together with \eqref{xbound} and the
\((p+1)(p-1)^2\) ordered terms in \eqref{torsionsum}, this gives
\begin{equation}\label{zheight}
 H(z_{a,b})\ll p^{3+3a+3b}H(t)^aH(s)^b .
\end{equation}
Here rationality is used after clearing denominators, since a
rational algebraic integer is an integer. The count of terms is
an archimedean cost only.

\begin{lem}\label{norm}
Choose one component of \(\cX_p\) and let \(Q\in\C[t,s,Z]\)
have total degree at most \(L\). Define
\[
           \mathcal N_Q(t,s)=\prod_\phi
                     Q(t,s,z_{a,b}(t,s,\phi)),
\]
the product being over the \(R\) labels of the chosen multiplier
class. This is a polynomial of degree at most \(6LR\) and
specializes to the indicated product at every geometric point of
\(U^2\) in characteristic zero, after extension of scalars to a
common algebraically closed field.
\end{lem}
\begin{proof}
The product is invariant under geometric monodromy. It belongs
to \(\C(t,s)\), and each torsion coordinate in the product is
integral over \(\C[t,s]\) by the division polynomial with constant
leading coefficient. The ring is integrally closed. Alternatively,
on \(U^2\) the norm is the determinant of multiplication in the
finite locally free algebra of the component. This description
proves the specialization assertion, including points where some
values of \(z_{a,b}\) agree. For the degree, \eqref{xbound} gives
\[
 |\mathcal N_Q(t,s)|\ll_{Q,p}
                  (1+|t|+|s|)^{6LR}.
\]
If the top homogeneous term had greater degree, specialize along
a complex line with generic direction and let the parameter go
to infinity to obtain a contradiction.
\end{proof}

The bound on degree is uniform in \(p\) although the growth
constant in the proof need not be. In using this lemma we will
check that \(Q\) does not vanish identically on any relevant
branch. This is a separate issue from bounding the degree.

\section{The degrees of the matched sums}\label{degrees}
\subsection{Generic recovery of the projective label}
Take the geometric generic point of the parameter plane or of a
curve meeting \(U^2\). Choose \(a,b\) so that the two vectors in
\eqref{torsionsum} are nonconstant, as in
Lemma~\ref{nonconstant}. Use any identification of each of the
two line sets with \(\cO_p=\PP^1(\Fp)\) by reference frames.
Let \(V\) be the augmentation space on this set over the algebraic
closure of the relevant function field. Subtract the mean from
each of the vectors and denote their resulting nonzero parts by
\(v,w\in V\).

The dot product is nondegenerate on \(V\), because the vector of
all ones has nonzero norm squared \(p+1\) in characteristic zero.
If \(\phi\) ranges over either full coset of \(G\), the vector
\(\phi^{-1}w\) ranges over a set whose span is \(V\) by
Lemma~\ref{groupfacts}. The average over the coset is zero. Thus
\(\la v,\phi^{-1}w\ra\) is nonconstant on each coset. The
contribution from the means is independent of \(\phi\).
Consequently the list of values in \eqref{torsionsum} is
nonconstant on each of the two sets of projective identifications.

\begin{prop}\label{labeldegree}
On either component over the whole plane the degree of
\(z_{a,b}\) over \(\C(t,s)\) is \(R\). Over a curve in the product
case of Lemma~\ref{goursat}, each branch of the sum has degree at
least \(p\) over the function field of the curve. The same holds
when the roles of the projections are exchanged.
\end{prop}
\begin{proof}
A continuation of the labeled value is the value at the continued
label. This follows either from the construction with finite
\'etale covers or by acting on all coordinates in the formula.
Over the plane the stabilizer of the value contains the twisted
diagonal stabilizing the label. Nonconstancy shows that this
larger stabilizer is proper. Maximality gives equality.  Its
index is \(R\), proving the first assertion.

In the product case either the first or the second copy of \(G\)
alone acts on the labels by all translations in that copy. It is
transitive on the relevant coset. Every value has proper stabilizer
in that subgroup by nonconstancy, hence orbit of size at least
\(p\). Passing to the whole monodromy can only increase the size
of the orbit.
\end{proof}

The proof uses characteristic zero for the representation on the
set of lines, though the lines themselves are in a two-dimensional
space over \(\Fp\). It does not require linear independence of
the coordinates of the two vectors.

\subsection{Persistence on curves of bounded degree}
For later use we isolate the large-prime consequence of
Bakker--Tsimerman.  A curve in the parameter plane is called
\emph{generically isogenous} if the two curves over an algebraic
closure of its function field are isogenous. This includes the
diagonal.

\begin{lem}\label{persists}
For every integer \(D_0\ge1\) there exists \(P(D_0)\) such that
if \(p>P(D_0)\) and \(T\) is an irreducible complex plane curve
of degree at most \(D_0\) meeting \(U^2\), then one of the
following holds.
\begin{enumerate}
\item Every point of \(T\cap U^2\) gives a geometrically isogenous
pair.
\item There are \(1\le a,b\le3\) for which every branch of
\(z_{a,b}\) over \(T\) has degree at least \(p\) over \(\C(T)\).
\end{enumerate}
\end{lem}
\begin{proof}
Suppose first that the pair is generically isogenous. Choose a
nonzero geometric isogeny of smallest degree. Its kernel must be
cyclic, since otherwise it contains the full \(\ell\)-torsion
for some prime \(\ell\) and the isogeny factors through
multiplication by \(\ell\). It follows that the two invariants
satisfy the modular equation for a cyclic isogeny of some degree
\(m\ge1\). This polynomial identity holds everywhere on \(T\).
The modular interpretation of the equation in characteristic
zero gives an isogeny at every point in the open plane. One can
also see the specialization directly by taking the scheme of
cyclic subgroups of order \(m\) in the first family. It is finite
over the base. Equality of the invariant of the quotient with
the second invariant cuts out a closed subscheme whose projection
is closed and contains the generic point. This argument includes
singular points of \(T\).

Assume now that the pair is not generically isogenous. At least
one parameter is nonconstant. The degree of its map to the line
is at most \(D_0\), by intersecting with a general coordinate
line.  Take \(P(D_0)\ge\max(D_0,18)\).
If only one parameter varies, the product case follows directly.
Otherwise Lemma~\ref{goursat} applies, with both projections of
monodromy full.  In the graph case we obtain a projective
congruence over \(\C(T)\). By Lemma~\ref{twist} there is a
linear congruence after twisting the second elliptic curve over
this field.

On the smooth projective normalization of \(T\) remove sufficiently
many points to obtain two smooth elliptic families and an
isomorphism of their \(p\)-torsion. In fact the isomorphism and
its inverse over the function field spread to an open by clearing
a finite number of denominators. Neither family is isotrivial,
and the gonality of the smooth completion is at most \(D_0\).
By the theorem of Bakker and Tsimerman \cite{BT}, for \(p\)
sufficiently large depending only on this bound, the two families
are isogenous over the geometric function field. This contradicts
the hypothesis, since the twist disappears over the algebraic
closure. The product case therefore holds. Choose the exponents at
the generic point of \(T\) and use Proposition~\ref{labeldegree}.
\end{proof}

The uniformity here concerns the degree of \(T\), with no bound
on its field of definition or the height of its coefficients.
In particular a new curve obtained by eliminating a torsion
coordinate separately in each residue class causes no change in
the cutoff on \(p\).  Later we will use a different argument
for small \(p\), retaining curves that give a projective
identification instead of concluding that they parametrize
isogenies.

\section{Power series and evaluation determinants}\label{local}
\subsection{Choosing an auxiliary prime}
We record a simple covering principle. Suppose a point in a
finite set has been assigned a nonzero integer of absolute value
at most \(C X^M\), where \(M>0\) and \(C\) are fixed.  Let
\(\delta>0\) be fixed. There exists a list of \(O_{C,M,\delta}(1)\)
distinct primes \(\ell\asymp X^\delta\) such that every point has
at least one prime on the list not dividing its assigned integer.
Indeed, for sufficiently large \(X\) at most \(1+M/\delta\)
primes greater than \(X^\delta\) can divide such an integer.
Choose more distinct primes than this, using successive dyadic
intervals and Bertrand's postulate. One may exclude any bounded
number of further primes, increasing the length of the preliminary
list. We can use this argument separately on each of several
sets, with the same bound on the number of primes, even if the
sets depend on \(X\).

For \(t=c/e\), \(s=c'/e'\) in lowest terms in \(U(\Q)\), a
typical choice of integer is
\[
               ce(c-e)c'e'(c'-e').
\]
For a prime avoiding this integer the two parameters are integral
and reduce into \(U(\F_\ell)\).  If a derivative of an integral
polynomial at the point is nonzero we can insert its numerator
as an additional factor, provided the polynomial has bounded degree
and polynomially bounded coefficients.

\subsection{Power series for an identification}
Take \(\ell\nmid 6p\). Fix two residues in \(U(\F_\ell)\) and
one projective linear identification of the geometric special
fibres on \(p\)-torsion. There are at most \(2R\) choices for the
last item.  Use a fixed embedding into an algebraic closure of
\(\Q_\ell\) to reduce the labels of the points under consideration.

\begin{lem}\label{series}
Take arbitrary lifts \(t_0,s_0\in\Z_\ell\) of the two residues.
Within the specified class each \(z_{a,b}\) is the evaluation
of a single integral power series in \(t-t_0,s-s_0\) over the
completed maximal unramified integers at \(\ell\).
If all points satisfy an integral equation \(F(t,s)=0\)
with \(F_s\) a unit modulo \(\ell\) at the residue, then both
parameters and all the matched sums have such expansions in the
one variable \(t-t_0\).  The symmetric assertion holds with \(F_t\)
a unit.
\end{lem}
\begin{proof}
Let \(W\) be the complete unramified valuation ring with residue
field \(\overline{\F}_\ell\) and uniformizer \(\ell\). Over
\(W[[T,S]]\) use \eqref{universal} with parameters \(t_0+T\)
and \(s_0+S\). The discriminants are units.  The ring is a
complete local ring with separably closed residue field, hence
strictly henselian. Multiplication by \(p\) on either elliptic
scheme has finite \'etale kernel. These kernels are therefore
constant, with a unique lift of each special-fibre section.
A nonzero section has affine coordinates in the ring, since it
avoids the origin on the closed fibre.  The finite group operations
on the lifts are determined by reduction.

In particular the given projective label determines which
sections are paired in the sum. The resulting expression belongs
to \(W[[T,S]]\). Substitution of the parameter differences
converges and recovers the torsion at each point by uniqueness
of the lifts.  No common rational choice of a torsion basis is
being made.

For the one-variable statement lift first the second residue
at the particular value \(t_0\) to the unique root \(s_*\)
in its class using Hensel's lemma.  Solving
\(F(t_0+T,s_*+S(T))=0\) with \(S(0)=0\) gives coefficients in
\(\Z_\ell\) successively, since the linear coefficient in \(S\)
is a unit. This integral series converges on \(\ell\Z_\ell\).
Its specialization is the unique solution in the second residue
class by the same simple-root criterion. Substitution into the
two-variable expressions, with the constant shift \(s_*-s_0\)
in \(\ell\Z_\ell\), proves the claim.
\end{proof}

\subsection{The two numerical valuation bounds}
For \(k=1,2\) let \(\sigma_k(N)\) be the sum of the total
degrees of the first \(N\) monomials in \(k\) variables, listed
in increasing order of total degree. The ordering of ties has
no effect. Then
\begin{align}
 \sigma_1(N)&=N(N-1)/2,\label{sigma1}\\
 \sigma_2(N)&=\frac{2\sqrt2}{3}N^{3/2}+O(N).\label{sigma2}
\end{align}
Indeed, through degree \(d\) in two variables the number and the
sum of degrees are
\[
              \frac{(d+1)(d+2)}2,\qquad
              \frac{d(d+1)(d+2)}3.
\]
The last incomplete degree adds \(O(N)\) to the second quantity,
and \(d=\sqrt{2N}+O(1)\).

\begin{lem}\label{evaldet}
Suppose each of \(N\) columns is the vector of values of an
integral power series on the same \(N\) points of
\((\ell W)^k\). The determinant has \(\ell\)-adic valuation
at least \(\sigma_k(N)\).
\end{lem}
\begin{proof}
First reduce modulo \(\ell^m\) for arbitrary \(m\). Only
monomials of degree less than \(m\) are needed for the
evaluations. Expand by columns. Each term with a repeated
monomial vanishes. For a monomial of degree \(i\) the column
of values belongs to \(\ell^i W^N\), so the determinant of
the selected columns has valuation at least the sum of the
degrees. Every surviving choice has sum at least \(\sigma_k(N)\).
Taking \(m>\sigma_k(N)\) proves the claim.
\end{proof}

This is the local divisibility argument of the determinant
method. For the method in counting rational points see
Heath-Brown \cite{HB}. The elementary column estimate also
appears in the determinant valuation argument of the anonymous
\(\mathrm{GL}_n\) project \cite{GLn}.  We include its
proof so that the choice of coefficient ring and the normalizing
valuation are explicit.

\begin{lem}\label{integerdet}
Suppose the columns are monomials in rational functions evaluated
at rational points, with rational coordinate values \(w_1,\dots,w_h\).
If the degree in coordinate \(i\) of each monomial is at most
\(D_i\), and \(H(w_i)\le B_i\) at every point, one can clear the
rows to obtain an integer determinant of absolute value at most
\[
                       N!\left(\prod_i B_i^{D_i}\right)^N.
\]
Every lower bound for the valuation of the original determinant
continues to hold at the corresponding prime.
\end{lem}
\begin{proof}
Write \(w_i=a_i/b_i\) in lowest terms at a row. Multiply that
row by \(\prod_i b_i^{D_i}\). A factor of exponent \(e_i\)
becomes \(a_i^{e_i}b_i^{D_i-e_i}\), bounded in absolute value
by \(B_i^{D_i}\). Expand the determinant by permutations. Row
multiplication by nonzero integers cannot decrease a valuation.
\end{proof}

In each application the columns are fixed before \(X\) tends
to infinity. When the product of their required prime powers
exceeds the archimedean bound, the determinant is zero. If this
holds for every \(N\) rows of a class, there is a single nonzero
rational linear combination of the \(N\) monomials vanishing on
the entire class. The same conclusion holds for a class with
fewer than \(N\) rows. Distinct monomials give a nonzero
polynomial in independent variables, even if the values being
tested satisfy further relations.

\section{The count on varying modular surfaces}\label{varying}
We prove Theorem~\ref{large}. Fix \(A,B,\ep>0\), take
\(0<\delta<\ep/4\), and throughout this section suppose
\(p\le(\log X)^A\).  We will impose successively a finite number
of lower bounds on \(p\), all depending at most on \(A,B,\ep\).
By \eqref{zheight}, for sufficiently large \(X\) all the
coordinates \(t,s,z_{a,b}\) have heights at most \(X^C\)
with a fixed \(C\ge B\). Here and below we may increase \(C\)
once to cover fixed multiplicative factors.

\subsection{An equation in each residue class}
Choose an auxiliary prime \(\ell\asymp X^\delta\) avoiding the
two bad reductions as in Section~\ref{local}. A bounded list
covers all points.  Fix the residues and the reduction of the
projective identification, and work separately with the two
components.  The total number of classes at one level is
\(O(X^{2\delta}p^3)\).

Choose \(a,b\) at the generic point of the parameter plane as
in Proposition~\ref{labeldegree}.  Put \(z=z_{a,b}\).  Use all
monomials of total degree at most \(L\) in the three coordinates
\(t,s,z\), so
\[
                         N=\binom{L+3}3 .
\]
For one class, Lemmas~\ref{series} and \ref{evaldet} give
divisibility of every evaluation determinant by
\(\ell^{\sigma_2(N)}\).  After clearing denominators the
archimedean bound is \(N!X^{3CLN}\). The ratio
\(\sigma_2(N)/(LN)\) tends to infinity with \(L\), by
\eqref{sigma2}. Choose \(L\) sufficiently large that
\[
                  \delta \sigma_2(N)>4CLN .
\]
For all sufficiently large \(X\) there is thus a polynomial
\(Q(t,s,Z)\ne0\) of total degree at most \(L\) with
\(Q(t,s,z)=0\) throughout the class.

We will use the same \(L\) in a one-variable determinant. For
\(N'=\binom{L+2}2\) require also
\[
                 \delta\sigma_1(N')>4CLN'.
\]
Both inequalities hold for every sufficiently large \(L\), so
this extra choice can be made before setting the cutoff on \(p\).
For \(R>L\), Proposition~\ref{labeldegree} implies that
\(\mathcal N_Q\) is nonzero, since the degree of \(Q\) in \(Z\)
is less than \(R\). Lemma~\ref{norm} shows that the pairs in
our class lie on complex plane curves of total degree
\(O_L(p^3)\). If a norm polynomial is a nonzero constant the
class is empty. Repeated components can be discarded.

\subsection{Large plane degrees}
At this step we use the following estimate, which will apply
again to the diagonal. We include the conversion from separate
heights, because a loss in that conversion affects the required
degree threshold.

\begin{lem}\label{projectivecount}
Let \(T\) be an irreducible complex affine plane curve of
degree \(D\). For \(H_0\ge1\) the number of rational pairs
\((x,y)\in T\) with \(H(x),H(y)\le H_0\) is
\begin{equation}\label{curvebound}
                         O(D^4 H_0^{4/D})
\end{equation}
with an absolute implied constant.
\end{lem}
\begin{proof}
If \(T\) has at most \(D^2\) such points we are done.
Otherwise it is defined over \(\Q\). Indeed, the matrix
of evaluations of monomials of degree at most \(D\) at
these rational points has a kernel of dimension one by
B\'ezout. The kernel has a rational generator, as the matrix
is rational, giving the required equation.

The integral projective closure of \(T\) has degree \(D\)
over \(\Q\). For \(x=a/b,\ y=c/d\) in lowest terms, the
projective point
\[
                    [1:x:y]=[bd:ad:bc]
\]
has height at most \(H_0^2\), using the maximum of the
absolute values of primitive integral coordinates.
Theorem~2 of Castryck, Cluckers, Dittmann and Nguyen
\cite{CCDN} gives \(O(D^4 M^{2/D})\) points of projective
height at most \(M\) on such a curve, uniformly in the
coefficients. Apply it with \(M=H_0^2\).
\end{proof}

The change to \(H_0^2\) can be essential. For instance, the
map \(z\mapsto(z^2,(z+1)^{-2})\) has image of plane degree
four. It is birational onto its image since subtracting \(z^2\)
from \((z+1)^2\) recovers \(2z+1\), and homogenizing the
three projective coordinates gives quartics with no common
zero. Each individual coordinate has height \(O(H(z)^2)\).
The parameters with \(H(z)\le c\sqrt{H_0}\) for a sufficiently
small fixed \(c>0\), apart from the poles, already give
\(\gg H_0\) rational points in the rectangle, by the elementary
count of relatively prime coordinates in Section~\ref{lower}.
This example explains why a projective estimate with the
original \(H_0\) would give too small a bound.

Choose an integer \(D_0>4B/\delta\). For an irreducible
component of degree \(D>D_0\) take \(H_0=X^B\) in
\eqref{curvebound}. The sum of the fourth powers of the
degrees is at most the fourth power of the total degree.
Consequently all the large components in one residue class
cost
\[
                           O_{B,L}(p^{12} X^\delta).
\]
The polynomial dependence on \(D\) in \eqref{curvebound}
is useful precisely because the degree can grow with \(p\).

\subsection{Bounded plane degrees}
Take an irreducible component \(T\) of degree \(D\le D_0\)
which meets \(U^2\).  We use the following elementary observation
also in the fixed-prime argument.

\begin{lem}\label{eqheight}
If \(T\) contains more than \(D^2\) distinct rational pairs
of coordinate heights at most \(X^B\), then it has a primitive
integral equation \(F(t,s)\) of degree \(D\) with coefficients
of absolute value at most \(X^{O_{B,D_0}(1)}\).
\end{lem}
\begin{proof}
Evaluate all plane monomials of total degree at most \(D\) at
the indicated points. Over \(\C\) the kernel of this evaluation
matrix is a line, since any polynomial in the kernel must contain
the irreducible component by B\'ezout.  The matrix is rational.
Clear each row as in Lemma~\ref{integerdet} and retain a maximal
independent set of rows. The signed maximal minors give an
integer kernel vector. The size of each cleared entry is at
most \(X^{2BD}\), and the order of the minors depends only
on \(D\). Dividing out the common integer factor proves the
assertion.
\end{proof}

Discard the \(O_{D_0}(1)\) pairs on any component with at most
\(D^2\) pairs. On each remaining component use the lemma. The
singular points also cost \(O_{D_0}(1)\), by intersecting with a
nonzero partial derivative. We can omit generically isogenous
components by the first part of the proof of Lemma~\ref{persists}.
For the others take \(p>P(D_0)\). Choose new exponents \(a,b\)
at the geometric generic point of \(T\) as in that lemma. Although
the values of \(z=z_{a,b}\) now change, the label which witnessed
a projective congruence gives a rational value of this new sum
at every pair being counted.

We cover the smooth points by a bounded list of new primes
\(\ell'\asymp X^\delta\) avoiding the bad reductions and the
numerator of a chosen nonzero partial derivative. The numerator
bound follows from Lemma~\ref{eqheight}, since the degree and
the input height exponents are bounded. Choose \(w=t\) when
\(F_s\) is a unit, and \(w=s\) when \(F_t\) is a unit.  Then
\(w\) is nonconstant on \(T\). For example, if \(t\) were
constant on \(T\), the irreducible equation would be linear
in \(t\) alone and \(F_s\) would vanish. We can use the crude
bound \(O(X^{2\delta}p^3)\) for the new classes on each
component, counting each choice of the free variable separately.

Within such a class \(w,z\) are evaluations of integral power
series in one variable. Apply the second choice of \(L\) to
the \(N'\) monomials of total degree at most \(L\) in \(w,z\).
The determinant bound now gives a nonzero polynomial
\(Q_1(w,Z)\) vanishing at all the pairs with their new
torsion value.  It is a nonzero polynomial in \(Z\) over
\(\C(T)\) since \(w\) is nonconstant. No branch of \(z\) on
\(T\) can satisfy this equation identically when \(p>L\), by
Lemma~\ref{persists}. Its plane norm therefore does not contain
\(T\). Intersecting the norm equation and \(T\) gives
\(O_{D_0,L}(p^3)\) points in the new class.

\subsection{Summing the estimates}
For each original class there are at most \(O_L(p^3)\) bounded
components. For each component the preceding bound, including the
discarded points, is \(O(X^{2\delta}p^6)\).  The original
classes number \(O(X^{2\delta}p^3)\). Combining this with the
large-degree estimate and summing over levels up to
\((\log X)^A\) gives
\[
                    O_{A,B,\delta}
                         (X^{4\delta}(\log X)^{O_{A,B,\delta}(1)}).
\]
All our lower cutoffs on \(p\) were fixed once \(A,B,\delta\)
were chosen.  Since \(4\delta<\ep\), this proves
Theorem~\ref{large}.  The argument counts triples even though
the choice of the label and both local coverings may count the
same pair several times.

\section{The diagonal and projective involutions}\label{involutions}
A pair on the diagonal lies on the same modular cover in both
coordinates. The product monodromy used in
Proposition~\ref{labeldegree} disappears.  We need a separate
estimate there, even to count linear congruences between distinct
rational twists.

\begin{thm}\label{involutioncount}
For \(\ep>0\), the number of pairs \((j,p)\) with \(j\in\Q\)
a non-CM invariant, \(H(j)\le X\), and \(p\ge13\) prime such
that the projective image on \(E[p]\) centralizes an involution
in \(\PGL_2(\Fp)\) is \(O_\ep(X^\ep)\).
\end{thm}
Here and below involutions have order exactly two. The property
depends only on \(j\). In particular the estimate applies to the
set of invariants alone even when infinitely many twists are
allowed.  We prove the result in two parts, using large degree
for variable \(p\) and genus for fixed \(p\).

\subsection{A function on the involution cover}
Take the finite \'etale cover of \(U\) whose geometric labels are
the projective involutions of \(E_t[p]\). Geometric monodromy
is conjugation by \(G\). For a label \(g\) put
\[
           u_D=U_{1,D}(t),\qquad z_g=\sum_D u_D u_{gD}.
\]
If the label is rational, \eqref{zheight} gives
\begin{equation}\label{diagheight}
                        H(z_g)\ll p^9 H(t)^2.
\end{equation}
We shall show that on each geometric component, every branch
has degree at least \(p\) over \(\C(t)\).

Work near the cusp in the analytic Tate uniformization with
parameter \(q\) and let \(w=q^{1/p}\). Fix a primitive \(p\)-th
root of unity \(\zeta\). In \(\C^\times/q^\Z\) the distinguished
line \(\infty\) is \(\mu_p\). The other lines \(a\in\Fp\)
are generated by the classes of \(\zeta^a w\). Use the Tate
coordinate
\begin{equation}\label{Tate}
     x(u)=\sum_{m\in\Z}\frac{q^m u}{(1-q^m u)^2}
                   -2\sum_{m\ge1}\frac{m q^m}{1-q^m}
\end{equation}
as in \cite[Chapter V]{Advanced}. This is legitimate for testing
equality of the values even if the coordinate change to
\eqref{universal} is only defined after scalar extension.  In
fact an affine change of \(x\) sends every \(u_D\) to \(A u_D+B\)
for common \(A\ne0,B\), so \(z_g-z_{g'}\) is multiplied by
\(A^2\). The terms linear in the old coordinates cancel since
the labels permute all the lines.

In the coordinates of \eqref{Tate} we have
\begin{align*}
  u_\infty&=A_0+O(w^p),
       & A_0&=\sum_{k=1}^{p-1}\frac{\zeta^k}{(1-\zeta^k)^2}\ne0,\\
  u_a&=2\zeta^a w+O(w^2).
\end{align*}
Each summand of \(A_0\) is negative real. For \(u_a\) take
the powers \(1,\ldots,p-1\) of the generator. The first
power contributes \(\zeta^a w\) from \(m=0\), and the last
contributes the same term from \(m=-1\), since
\(v/(1-v)^2=v^{-1}/(1-v^{-1})^2\).
All the intermediate powers contribute only higher orders.
The subtracted series in \eqref{Tate} starts in degree \(p\).

Every conjugacy orbit has a representative moving \(\infty\),
by transitivity and faithfulness of \(G\) on the line set.  If
\(g\infty=a\), the first term of \(z_g\) is
\(4 A_0\zeta^a w\), as both ordered pairs involving infinity
occur. Conjugation by the translations fixing infinity varies
\(a\) through all \(p\) values. These conjugates thus give
distinct values as functions, proving the degree assertion for
every branch in the orbit.

\subsection{The varying-prime count}
For an orbit \(\mathcal O\) of labels, the polynomial
\[
                 P_{\mathcal O}(t,Z)
                    =\prod_{g\in\mathcal O}(Z-z_g)
\]
has coefficients in \(\C[t]\). This follows from integrality
over the affine parameter line and monodromy invariance as in
Lemma~\ref{norm}.  Its degree is at most \(2|\mathcal O|\),
since \eqref{xbound} gives
\[
        |z_g|\ll p^7\max(1,|t|)^2
\]
and the coefficient of \(Z^{|\mathcal O|-i}\) thus has degree
at most \(2i\) in \(t\). Every irreducible factor has degree
at least \(p\) in \(Z\) by the cusp calculation. There are
no additional vertical components since the polynomial is
monic. The sum of all degrees over the orbits is \(O(p^2)\).
Indeed projective involutions are represented by the invertible
trace-zero matrices up to scalar, an open in a projective plane.
The trace characterization follows from Cayley--Hamilton for
a nonscalar matrix with scalar square.

Lemma~\ref{symprime} restricts the levels in the theorem to
\(p\ll(1+\log X)^C\). Thus \eqref{diagheight} implies
\(H(t),H(z_g)\le X^3\) for large \(X\). Apply
Lemma~\ref{projectivecount} to every irreducible component
over \(\C\). Here the projective height after taking a common
denominator is at most \(X^6\).
Counting the rational pairs \((t,z_g)\) gives an upper bound
for the number of first invariants with a rational label. The
bound at one prime is
\begin{equation}\label{invbound}
                   O\bigl(p^8 X^{12/p}\bigr),
\end{equation}
since the sum of the fourth powers of the degrees is
\(O(p^8)\). All \(p>24/\ep\) together therefore contribute
\(O_\ep(X^\ep)\).  For the remaining finite range the exponent
\(12/p\) in \eqref{invbound} is too large. We now return to
the original, smooth cover over \(U\).

\subsection{The genus at each fixed prime}
The centralizer in \(\widetilde G\) of an involution is the
normalizer of its torus, split or nonsplit. Indeed it preserves
the unordered pair of eigenlines. Conversely preserving the
pair suffices to centralize the involution projectively, since
inversion preserves the eigenvalue ratio \(-1\).
The split torus has order \(p-1\), and the nonsplit one is
\(\F_{p^2}^\times/\Fp^\times\) of order \(p+1\). The
normalizer in each case has twice the indicated order, since
the exchange of the two eigenlines is realized over \(\Fp\).
The split torus realizes both determinant square classes, as
does the nonsplit one by surjectivity of the field norm.
Consequently a \(G\)-orbit has length
\[
                         N\ge p(p-1)/2 .
\]

We count fixed points within this orbit of the three inertia
generators at \(0,1,\infty\).
\begin{itemize}
\item An element of order three is semisimple. Its eigenvalue
ratio is different from its inverse, so its projective
centralizer is the torus. There is at most one involution in it.
\item An element of order two has the normalizer just described
as centralizer. The torus itself contains one involution. In
the other coset half the elements have each determinant square
class. Since the labels of an orbit all have the same class,
at most \((p+1)/2+1\) labels are fixed.
\item An element of order \(p\) is conjugate in
\(\widetilde G\) to a nonzero translation, whose centralizer
is the translation group. No label is fixed.
\end{itemize}
For a permutation of prime order \(q\) on \(N\) letters with
\(f\) fixed points, the total ramification in that fibre is
\((1-1/q)(N-f)\). Riemann--Hurwitz for the smooth compactification
of the orbit cover gives
\[
            2\gamma-2\ge
             N(1/6-1/p)-(p+3)/4-2/3>0 .
\]
For the last inequality insert \(N\ge p(p-1)/2\).
The resulting quadratic is positive at \(13\) and increasing
thereafter. Each component is defined over a number field
after a finite extension of constants. Faltings' theorem
\cite{Faltings} gives only finitely many points defined over
that number field. Every rational label on the open cover
gives one of the points counted in this way. We have made no
claim that a point on a possibly singular plane image lifts
rationally. This completes the proof of
Theorem~\ref{involutioncount}.

\subsection{Two applications to special partners}
Let the first invariant be non-CM. If the second invariant is
\(0\) or \(1728\), the extra automorphisms of the second curve
have a Galois-stable unordered pair of distinct eigenlines over
\(\overline{\F}_p\), also stable under the coefficient Frobenius.
For example use an automorphism of order three in the first case
and order four in the second. Their characteristic polynomials
are \(T^2+T+1\) and \(T^2+1\), respectively, with distinct roots
for our primes. This follows from the automorphism relations
and determinant one. The unique projective involution fixing
both eigenlines individually is defined over \(\Fp\). Indeed
in an eigenbasis it has ratio \(-1\), unchanged by exchange,
so the projective matrix is Frobenius fixed. It commutes with
the Galois action projectively. Transport it by any projective
congruence to the first curve.

If instead \(j(E')=j(E)\) and the two curves are distinct twists,
a linear congruence gives a matrix \(M\) satisfying
\[
          \rho(\sigma)M\rho(\sigma)^{-1}=\chi(\sigma)M
\]
with a nontrivial sign character \(\chi\). Thus \(M\) has trace
zero and its projective class is a centralizing involution.
In both cases Theorem~\ref{involutioncount} bounds the set of
possible first invariants by \(O_\ep(X^\ep)\), independently
of the partner height.

\section{A gonality estimate including level nineteen}\label{gonality}
For the remainder of the proof we can keep a prime \(p\ge19\)
fixed while \(X\) increases. This changes the role of monodromy.
To obtain estimates up to a fixed height exponent we need a
numerical lower bound on a degree, uniform down to the smallest
prime. We give a direct argument at the full level.
Recall \(Y=X(p)_{\C}\) and \(R,\alpha_p\) from \eqref{genus}.
In particular \(R\ge3420\) and \(g(Y)\ge196\).

\begin{prop}\label{gon16}
For every prime \(p\ge19\), the gonality of \(Y\) is at least
sixteen.
\end{prop}

For the analytic use of gonality in the theory of modular curves
see Abramovich \cite{Abramovich}. The point of the following
proof is the explicit small-level threshold. We use the
Castelnuovo--Severi argument on a product with a line, treating
the equality case separately.

\subsection{Generation by translates}
Suppose \(f:Y\to\PP^1\) is a map of degree \(e\le15\). Let
\(W\) be the smooth projective curve whose function field is
generated by the \(G\)-translates of \(f\).  The map \(Y\to W\)
is equivariant. The action on \(W\) is faithful, since otherwise
simplicity of \(G\) makes \(f\) invariant and \(R\mid e\).
The genus of \(W\) is at least two. In genus zero the finite
subgroup classification in \(\PGL_2(\C)\) excludes \(G\),
a nonabelian simple group of order greater than \(60\)
\cite{Beauville}. In genus one a finite group of automorphisms
is an extension of a cyclic group by a group of translations,
so is solvable.

The image in \(W\) of a cusp has stabilizer of order divisible
by \(p\). Apply Riemann--Hurwitz to the quotient by \(G\).
We claim
\begin{equation}\label{genusW}
               (2g(W)-2)/R\ge 1/6-1/p.
\end{equation}
If the quotient has positive genus, the ramification term of
this one orbit already gives at least \(1-1/p\).
If it has genus zero and at least four branch points, the bound
is at least \(-2+3/2+1-1/p=1/2-1/p\). There must be at least
three branch points for genus zero by positivity. With exactly
three branch points the other two indices cannot both be two.
Their reciprocals sum to at most \(1/2+1/3\), proving
\eqref{genusW}.  Thus \(g(W)\ge g(Y)\) and \(Y\to W\) has
degree one by Riemann--Hurwitz again.

\subsection{A genus inequality and its equality case}
For a collection of nonconstant functions of equal degree \(e\)
generating the function field of a smooth complex projective
curve \(Y_1\), we have
\begin{equation}\label{equaldeg}
                       g(Y_1)\le(e-1)^2.
\end{equation}
Here is an induction which keeps track of equality.  For one
function the curve is rational. Otherwise let all but the last
function define a quotient \(Y_0\), put \(k=\deg(Y_1\to Y_0)\)
and \(g_0=g(Y_0)\). By induction \(g_0\le(e/k-1)^2\).
The last function and the quotient together give a birational
map to a curve in \(Y_0\times\PP^1\) of projection degrees
\(k,e\). Its arithmetic genus is \(kg_0+(k-1)(e-1)\) by
adjunction \cite[Chapter V]{Hartshorne}. Indeed its divisor
class has the two indicated fibre degrees and there is no mixed
class on a product with \(\PP^1\). The geometric genus cannot
exceed the arithmetic genus, so
\[
 g(Y_1)\le k(e/k-1)^2+(k-1)(e-1)
         =(e-1)^2-e(k-1)(e/k-1).
\]
This proves \eqref{equaldeg} and records the loss for a proper
intermediate degree \(1<k<e\).

Apply this to a minimal subcollection of the translates generating
\(\C(Y)\). If \(e\le14\) then \((e-1)^2\le169\), impossible.
Thus \(e=15\) and equality holds with \(g(Y)=196\).
At the last step minimality gives \(k>1\), so the loss just
computed forces \(k=15\). Every preceding function has degree
one on the preceding quotient. Hence two translates \(x,y\)
already induce a birational map to a curve of bidegree
\((15,15)\) in \(\PP^1\times\PP^1\). The arithmetic genus is
\(196\), so there are no singularities. We may identify \(Y\)
with this embedded curve.

\subsection{Ruling out a third pencil}
Two functions give the same pencil here if they differ by a
fractional linear transformation. Suppose that a translate
\(z\) gives a third pencil, and let \(D\) be the fibre over a
sufficiently general value of \(z\). Its fifteen points are
distinct. Group them according to their \(x\)-coordinates.
Every group has size
\[
                       [\C(Y):\C(z,x)] .
\]
Indeed the normalization of the image of \((z,x)\) gives a
factorization into two finite maps. A general \(z\)-value avoids
their branch loci and the singular images. Equality of \(x\)
on the chosen fibre is then equality of the intermediate point.
The size divides fifteen and is strictly less than fifteen, since
otherwise \(x\) would be a degree-one function of \(z\).  Thus
each group has size at most five. The same argument applies to
the \(y\)-coordinates.

Fix \(P\in D\).  Of the other fourteen points, at most four
share its \(x\)-coordinate and at most four share its
\(y\)-coordinate. These two lists are disjoint by the embedding.
Cover the first list by horizontal lines and the second by
vertical lines, all missing \(P\). Each remaining point can
be covered by a line in either direction missing \(P\).
We may thus use seven lines in each direction, allowing repeats,
and then augment them to thirteen in each direction, still avoiding
\(P\). The product of their equations is a section of
\(\cO(13,13)\) vanishing on \(D-\{P\}\) and nonzero at \(P\).
By adjunction this line bundle restricts to \(K_Y\).
Varying \(P\) shows that the evaluation of the canonical system
at \(D\) has rank fifteen. But Riemann--Roch gives
\[
          h^0(K_Y)-h^0(K_Y-D)=16-h^0(D)\le14
\]
since \(D\) moves in the pencil of \(z\). This contradiction
excludes the third pencil.

There are therefore exactly two pencils among the translates.
The simple group \(G\) has no quotient of order two, so it
preserves each. Its induced action on either parameter line is
trivial by simplicity and the finite subgroup classification
used earlier. Then \(f\) would be \(G\)-invariant, contrary to
its degree. This proves Proposition~\ref{gon16}.

\section{Finiteness of the low-degree projections}\label{fixedcovers}
Our next step concerns a family of plane curves of bounded degree.
The family may depend on \(X\) and even on a choice of auxiliary
residue class. We want a finite list valid for all these choices.
There are two degree parameters in the argument. The plane degree
can be arbitrarily large but bounded in advance. The degree of
projection on the first factor must be strictly below sixteen.

\begin{prop}\label{finiteness}
Fix \(p\ge19\) and an integer \(D_0\ge1\). There are only
finitely many irreducible complex plane curves \(T\) of degree
at most \(D_0\) meeting \(U^2\) such that
\begin{enumerate}
\item the projection to \(t\) has degree \(1\le e<16\), and
\item the two curves with parameters \(t,s\) admit a projective
congruence over \(\C(T)\).
\end{enumerate}
\end{prop}

\begin{proof}
The hypothesis gives a section of the projective label cover
at the generic point of \(T\). Choose one of the two components
over the plane and one label of the appropriate multiplier class
for the reference frames. The section defines a curve birational
to \(T\) in the twisted diagonal quotient of \(Y\times Y\).
Take the inverse image on the product over \(U^2\) and then
the divisor closure, with no added boundary fibres. Denote this
effective divisor by \(D\). It is invariant under the chosen twisted
diagonal action of \(G\).  It has no components vertical over
the first \(Y\). All its components meet the open and dominate
the lifted curve over \(T\).

The degree of \(D\) over the first \(Y\) is \(e\).
Indeed, the map to the twisted quotient over \(U^2\) is finite
\'etale of degree \(R\), so the degree of the composite of
\(D\) with the first parameter map is \(Re\), counted over all
components.  The map \(Y\to\PP^1\) also has degree \(R\),
which proves the assertion. Likewise the second degree \(e'\)
is at most \(D_0\). If the second projection were constant we
would take the second degree to be zero. In fact the latter case
is already excluded by Lemma~\ref{goursat} and the nontrivial
first monodromy.

We show that only finitely many line bundles \(\cO(D)\) arise.
First the integral cohomology classes of the divisors are in
a finite set. On each copy of \(Y\) take a positive area form
of mass one. With the sum of the pullbacks as K\"ahler form,
the area of \(D\) is \(e+e'\), computed by integration on the
normalizations with their multiplicities.  Choose a basis of
the free part of \(H^2(Y\times Y,\Z)\) with smooth real
representatives.  The absolute integral of each such form over
\(D\) is bounded by a constant times this area, using its
bounded pointwise norm on the compact product. The periods
are integers. Poincar\'e duality thus bounds the integral class
up to the finite torsion subgroup.

For a fixed class, two candidate bundles differ by a \(G\)-fixed
element of
\[
          \Pic^0(Y\times Y)=\Pic^0(Y)\times\Pic^0(Y).
\]
This decomposition is given by pullback from the two projections,
as follows from the degree-one K\"unneth decomposition and the
exponential sequence. On either factor the sum of the actions
of all \(g\in G\) is zero. In fact it is pushforward of a divisor
class to \(Y/G=\PP^1\) followed by pullback. For a point with
nontrivial stabilizer, the repetitions in the group sum are just
the ramification multiplicities in the pullback.  The twisted
action on the second factor changes only the enumeration of \(G\).
Every invariant element is therefore killed by \(R\), leaving
a finite set of choices on the two complex tori.

Finally suppose two such divisors are linearly equivalent.
On a general fibre of the first projection their restrictions
are linearly equivalent effective divisors of degree \(e<16\)
on \(Y\). If distinct they give a nonconstant meromorphic
function on \(Y\) of degree at most \(e\), after canceling any
common part. This contradicts Proposition~\ref{gon16}. Thus
the divisors agree on general fibres. Neither has a vertical
component, so they are equal. We have proved finiteness of the
possible \(D\) and hence of their images in the parameter
plane.
\end{proof}

The line-bundle argument uses bounded degree in \emph{both}
projections.  In particular it is not an assertion about every
curve of small first degree on the projective quotient. In our
application the degree of a plane norm polynomial will give
the second bound. The strict inequality \(e<16\) enters only in
recovering the divisor from its bundle.

\subsection{A projection of degree one}
We will need the following elementary rigidity consequence of
the three branch indices. Define on \(\PP^1(\C)\)
\[
 m(0)=3,\qquad m(1)=2,\qquad m(\infty)=p,\qquad
 m(x)=1\quad\text{otherwise}.
\]
If a nonconstant map to the parameter line has local degree
\(e_x\) at \(x\), the order of the inertia of its pulled-back
projective cover at \(x\) is
\[
               m(f(x))/\gcd(e_x,m(f(x))).
\]
This follows by taking the \(e_x\)-th power of a local
monodromy generator.

\begin{lem}\label{linearprojection}
If \(s=f(t)\) is rational and a projective congruence exists
over \(\C(t)\), then \(f(t)=t\).
\end{lem}
\begin{proof}
A constant \(s\) gives trivial projective monodromy and is
impossible.  For nonconstant \(s\), equality of the projective
inertia orders gives at every \(x\)
\[
       m(x)=\frac{m(f(x))}{\gcd(e_x,m(f(x)))} .
\]
Since the gcd is at most \(e_x\), we have
\[
 1-\frac{1}{m(x)}
   \ge e_x\left(1-\frac{1}{m(f(x))}\right)-(e_x-1).
\]
Summing, and using \(\sum(e_x-1)=2\deg f-2\), gives
\(\alpha_p\ge(\deg f)\alpha_p\), with \(\alpha_p>0\).
So \(f\) is an automorphism. The three nontrivial orders are
distinct and \(f\) fixes all three points. It is the identity.
\end{proof}

\section{Two determinants at a fixed level}\label{two}
We can now prove the counting estimate which controls the height
ranges in Theorems~\ref{sharp} and \ref{long}. Here we count first parameters directly, allowing
many partners at any one of them.

\begin{prop}\label{rect}
Fix a prime \(p\ge19\), positive constants \(\lambda,\beta\),
and two positive real numbers \(u,v\) with
\begin{equation}\label{uv}
             u^2>\lambda\beta/760,\qquad
             u+16v>2\lambda .
\end{equation}
Consider all pairs in \(U(\Q)^2\) with
\begin{equation}\label{rectangle}
           H(t)\ll X^\lambda,\qquad H(s)\ll X^\beta
\end{equation}
that admit a projective congruence and satisfy \(s\ne t\).
Their first coordinates are contained in the union of
\begin{enumerate}
\item a set of size \(O(X^{2u+v})\), and
\item the images of rational points under the first projections
of finitely many fixed smooth projective geometrically integral
curves over \(\Q\). These projections have degrees
\(2\le e<16\).
\end{enumerate}
Each curve in the second part is the normalization of a plane
curve \(T\) satisfying the hypotheses of
Proposition~\ref{finiteness}. On its function field over \(\C\)
the two parameters are nonconstant and projectively congruent.
\end{prop}

Here the constants in the height bounds in \eqref{rectangle}
are fixed. The finite list may depend on the level and on the
numbers in the proposition, but is independent of the points
and \(X\). We prove the assertion in several steps.

\subsection{The first determinant}
Choose the exponents at the generic point of the plane and set
\(z=z_{a,b}\) as in Section~\ref{degrees}. By \eqref{zheight}
there is a fixed \(C_0\) with \(H(z)\ll X^{C_0}\).
Fix an integer \(D\) to be chosen large, and let
\[
                J=\left\lfloor\lambda D/\beta\right\rfloor .
\]
Use the rectangular set of monomials
\begin{equation}\label{rectanglemonomials}
  t^i s^j z^k,\qquad 0\le i\le D,\quad 0\le j\le J,\quad
              0\le k<R .
\end{equation}
The use of precisely \(R\) exponents for \(z\) lets us keep
the degree in \(z\) below its generic degree while gaining a
factor \(R\) in the column count
\[
                       N=(D+1)(J+1)R .
\]
With \(D\) large the costs of \(t^D\) and \(s^J\) in the
height bound are nearly equal.

Take primes \(\ell\asymp X^u\) as in Section~\ref{local}, using
a bounded list avoiding \(6p\) and covering all points
by classes with good reduction into \(U^2\). Work separately on each component,
and divide the points according to both those residues and the
reduced projective identifications. There are \(O_p(X^{2u})\)
classes, since there are \(O(\ell^2)\) residue pairs and at
most \(2R\) possible labels for each pair. A point eligible for
several primes can be assigned to any one of them.

Fix a class. For an evaluation determinant of \eqref{rectanglemonomials}
on \(N\) rows the valuation at \(\ell\) is at least
\(\sigma_2(N)\). Clear denominators by Lemma~\ref{integerdet}.
The resulting integer has absolute value
\[
      \ll_{D,p} X^{N(\lambda D+\beta J+C_0(R-1))}
             \le O_{D,p}(1)X^{N(2\lambda D+C_0(R-1))}.
\]
The logarithm of its forced divisor, divided by \(ND\log X\),
has lower limit at least \(u\sigma_2(N)/(ND)\) as \(X\)
increases. As \(D\to\infty\), this last expression tends to
\begin{equation}\label{Dlimit}
               u\frac{2\sqrt2}{3}\sqrt{R\lambda/\beta}.
\end{equation}
This is strictly greater than \(2\lambda\). Indeed the
equivalent inequality is
\[
                    u^2>\frac{9\lambda\beta}{2R},
\]
and \(2R/9\ge 760\).  Thus we may first choose a fixed \(D\)
so that \(u\sigma_2(N)>N(2\lambda D+C_0(R-1))\), and then
take \(X\) sufficiently large. Every determinant vanishes.
The \(C_0(R-1)\) term explains why we made the choice at a
fixed level.

This produces a nonzero polynomial \(Q\) in the span of
\eqref{rectanglemonomials} vanishing on the class. By
Proposition~\ref{labeldegree} its norm on the chosen component
is nonzero. Lemma~\ref{norm} confines all pairs to a bounded
number of irreducible complex plane curves, each of degree at
most some \(D_0\) fixed independently of the class and of \(X\).
We retain the original class even after passing to a component
of this plane equation.

\subsection{Separating the fixed list}
Take one such component \(T\). If the first coordinate is
constant the entire component costs at most one first parameter.
Otherwise let \(e\) be the degree of the first projection.
Equivalently \(e\) is the degree in \(s\) of an irreducible
defining polynomial of \(T\).

When \(e<16\), Lemma~\ref{goursat} separates product monodromy
from graph monodromy. In the graph case the curve is in the
fixed finite list of Proposition~\ref{finiteness}. Consider all
such curves at once. If a curve is not defined over \(\Q\) it
has a distinct conjugate under \(\Aut(\C/\Q)\). To see this,
normalize a nonzero coefficient of its equation to one. A
remaining coefficient outside \(\Q\) is moved by an automorphism,
using an algebraic conjugate or extending a transcendence basis.
All rational points lie on both curves and are finite in number.
For a curve defined over \(\Q\), singular points and points at
infinity may be set aside as a finite set. Every smooth rational
point has a rational preimage on the normalization, which is
geometrically integral since we started with a geometrically
irreducible curve. Degree one gives only \(s=t\) by
Lemma~\ref{linearprojection}, so the remaining degrees are in
the specified interval. The second function is nonconstant
because its monodromy is full.

\subsection{A function on each remaining curve}
For the other components with \(e\ge1\) we need a rational value
\(w\) at each labeled point whose generic degree over \(\C(t)\)
is at least sixteen. There are two choices.
\begin{itemize}
\item If \(e\ge16\), take \(w=s\).
\item If \(e<16\) with product monodromy, use a new
\(w=z_{a,b}\) chosen at the generic point of \(T\).
By Proposition~\ref{labeldegree} every branch has degree at
least \(p\ge19\) over \(\C(T)\), hence at least this much over
\(\C(t)\). This includes a horizontal component.
\end{itemize}
In each case \(H(w)\ll X^{C_1}\) at rational pairs with their
rational labels, with a fixed \(C_1\) independent of the class,
and \(w\) is integral at \(\ell\). In the second case this
follows from Lemma~\ref{series} for the new choice of the sum,
using the original good reduction.

Any nonzero polynomial \(Q_1(t,W)\) of bounded degree with
\(\deg_W Q_1<16\) cuts out only boundedly many pairs on \(T\)
with \(Q_1(t,w)=0\). For \(w=s\) use B\'ezout and the lower
bound on \(e\). For a torsion sum, form the norm of \(Q_1\)
over the plane, as in Lemma~\ref{norm}. Its restriction to
\(T\) is nonzero since no one of its factors can vanish at the
generic point. B\'ezout applies with a degree bound independent
of the coefficients. This proves the assertion in both cases
without choosing a global branch of \(w\) on \(T\).

\subsection{The second determinant}
For a given \(T\) in a given original class, if there are at
most \(D_0^2\) distinct rational pairs, the required contribution
is already bounded. Otherwise take the primitive equation \(F\)
of Lemma~\ref{eqheight}, with a height exponent covering
\eqref{rectangle}. Separate off its boundedly many singular
points. As in Section~\ref{varying} take a fresh bounded list of
primes \(\ell'\asymp X^v\) to avoid the numerators of the
nonzero derivatives and the bad reductions of the two parameters.
Ensure that \(\ell'\) differs from the original prime \(\ell\).
By primitivity \(F\) is nonzero modulo any such prime and has
at most \(D_0\ell'\) affine zeros there. Indeed for a polynomial
of total degree \(d\) having degree \(h\) in the second variable,
its leading coefficient vanishes at at most \(d-h\) first
coordinates, and each of the other fibres costs at most \(h\).
Fixing the new residue pair, the nonzero partial and the
reduced label therefore divides these points into \(O(X^v)\)
subclasses, with constants allowed to depend on \(p\).

Use the columns
\[
               t^i w^j,\qquad 0\le i\le L,\qquad 0\le j<16,
               \qquad N'=16(L+1).
\]
The prime \(\ell'\) gives valuation at least
\(N'(N'-1)/2\) by the one-variable part of Lemma~\ref{series}
and Lemma~\ref{evaldet}. The free coordinate need not be
\(t\). For example, at a vertical tangent both \(t\) and \(w\)
can be expanded in the difference of the \(s\)-coordinates.

At the original prime \(\ell\) fix an integer lift \(t_0\)
of the common residue of \(t\). Replacing \(t^i w^j\) by
\((t-t_0)^i w^j\) is a unitriangular column operation for each
fixed \(j\), and \(w\) is integral at this prime. Hence the
very same rational determinant has valuation at least
\[
                      \frac{16L(L+1)}2
\]
at \(\ell\). The two valuation arguments may use different
coordinates because each is a statement about the determinant
before clearing denominators. After clearing, the integer
determinant has absolute value
\[
                         \ll_{p,L} X^{N'(\lambda L+15C_1)} .
\]
If it is nonzero, the product of its two forced divisors is
at most this bound.  The exponent of \(X\) in the lower bound,
divided by \(N'L\), tends as \(L\) increases to
\[
                 \frac u2+8v ,
\]
whereas the normalized exponent in the upper bound tends to
\(\lambda\). By \eqref{uv} fix \(L\) large enough to force
vanishing for all sufficiently large \(X\).  Each subclass thus
supplies a polynomial \(Q_1\) of the required kind, so has
boundedly many pairs.  This gives \(O(X^v)\) first parameters
per component in a class, and \(O(X^{2u+v})\) such parameters
in total. Together with the fixed list this proves
Proposition~\ref{rect}.

\section{Quadratic projections and branch fibres}\label{qproj}
We turn to the proof of Theorem~\ref{quadratic}. Its role is
to remove precisely the rational curves of first degree two
from the second conclusion of Proposition~\ref{rect}.
The argument works separately at every prime \(p\ge19\).

\subsection{Two projections from one cover}
Let \(t,s\in\C(z)\) be as in that theorem, so \(\deg t=2\).
The pullback of the projective full-level cover along \(t\)
is connected, since \(G\) has no subgroup of index two.
A projective identification makes the monodromies of \(t\)
and \(s\) conjugate in \(\widetilde G\). In particular both
have full image and the same kernel.

If \(s\in\C(t)\), the identification descends to \(\C(t)\).
Indeed two possible projective identifications would differ by
an element centralizing the full image, which is impossible by
Lemma~\ref{groupfacts}. The nonidentity automorphism of the
quadratic extension \(\C(z)/\C(t)\) must fix the unique
identification of the two systems pulled back from \(\C(t)\).
Thus the label is rational over \(\C(t)\), and
Lemma~\ref{linearprojection} proves \(s=t\).

We may now assume that
\[
                          \C(t,s)=\C(z).
\]
Put \(D=\deg s\), and let \(C\) be the smooth connected
compactification of the common pullback of \(Y\) over the
\(z\)-line, identified using equality of the two kernels.
There are maps
\[
                  f_1:C\longrightarrow Y,\qquad
                  f_2:C\longrightarrow Y
\]
of degrees two and \(D\), respectively. Indeed their compositions
with \(Y\to\PP^1\) have degrees \(2R\) and \(DR\), and the
projective full-level pullbacks are connected of degree \(R\).
The map \((f_1,f_2)\) is birational onto its image. The two
parameters recover \(z\) generically, and the first lift
together with \(z\) recovers the point of the pullback.

Let \(a,b,c\) be the indicators that the map \(t\) has a branch
value at \(0,1,\infty\), respectively. A separable double cover
of the projective line by itself has two distinct simple branch
values, so \(a+b+c\le2\).  Put
\[
                    r=2-a-b-c+\frac a3+\frac cp .
\]
Pulling this double cover back to \(Y\), a point lying above
a branch value gives simple ramification if the modular index
is odd, and no ramification if it is even. This follows by
normalizing the local equation \(u^2=v^m\) after absorbing a
unit. The \(2-a-b-c\) ordinary branch values each contribute
\(R\), the value \(0\) contributes \(R/3\) if present, the
value \(1\) contributes zero, and infinity contributes \(R/p\)
if present. Thus
\begin{equation}\label{qrh}
                    2g(C)-2=R(2\alpha_p+r).
\end{equation}

\subsection{The genus interval}
We need bounds from both maps to \(Y\). Riemann--Hurwitz for the
second map gives the lower bound in
\begin{equation}\label{interval}
        RD\alpha_p\ \le\ 2g(C)-2\
                 \le R(2+D)\alpha_p+4D .
\end{equation}
For the upper bound, let \(Z\) be the integral image in
\(Y\times Y\). The fibre classes \(F_1,F_2\) satisfy
\[
 F_1^2=F_2^2=0,\qquad F_1F_2=1,\qquad
 ZF_1=2,\qquad ZF_2=D .
\]
Hence \(Z-DF_1-2F_2\) is orthogonal to \(F_1+F_2\), an
ample class. The Hodge index theorem
\cite[Chapter V]{Hartshorne} gives \(Z^2\le4D\).
Adjunction computes the arithmetic genus with canonical
intersection \((2+D)(2g(Y)-2)\). Since \(C\) is the
normalization, its genus is bounded above by this arithmetic
genus, proving \eqref{interval}.

From \eqref{qrh} and \eqref{interval} we obtain
\begin{equation}\label{boundsD}
    D\le 2+2/\alpha_p\le2+228/13<20,\qquad
    r\le D(\alpha_p+4/R)<D/6.
\end{equation}
Here \(r\le2\), \(\alpha_p\ge13/114\), and \(4/R<1/p\).
The term \(4/R\) in this argument is important. Discarding
the self-intersection term in \eqref{interval} would require
a separate justification which the bidegree does not supply.

\subsection{Counting inertia points}
The two maps must have the same inertia orders at every
point of the \(z\)-line. First they have the same pole set.
A pole of \(t\) has multiplicity one or two and gives inertia
of order \(p\). Thus it is also a pole of \(s\). Any additional
pole of \(s\) has trivial order \(p\) part and must have
multiplicity divisible by \(p\). This is impossible since
\(D\le19\), \(p\ge19\), and we already have a pole.

There are \(2-a\) points of order three, all over zero for
each map, and \(2-2b\) points of order two, all over one.
For instance when \(a=1\) the double zero of \(t\) still
has order three, while for \(b=1\) the double point over one
has trivial inertia. Consequently for \(s\) we have the bounds
\[
\begin{array}{c|c|c}
 \text{value} &\text{nontrivial inertia}
               &\text{upper bound for the fibre size}\\ \hline
 0& 2-a\ \text{of order }3 & D/3+2(2-a)/3\\
 1& 2-2b\ \text{of order }2 & D/2+(2-2b)/2\\
 \infty& 2-c\ \text{of order }p & 2-c .
\end{array}
\]
Indeed, over zero each point of trivial inertia has multiplicity
at least three and the designated points have multiplicity at
least one. The second row uses the same argument with two.
Also \(D\) is even, since over one there is an even number of
odd local degrees.

The three actual counts sum to at least \(D+2\) by
Riemann--Hurwitz, with equality if and only if all ramification
of \(s\) occurs over these three values. Summing the upper
bounds and rearranging gives
\begin{equation}\label{evenbound}
              D\le 14-4a-6b-6c=6r+2-6c/p .
\end{equation}
By \eqref{boundsD} the right side is strictly less than
\(D+2\). Both \(D\) and the integral upper bound in
\eqref{evenbound} are even, so equality holds throughout.
Thus \(s\) has no ramification outside the three fibres.
Above zero the designated points have local degree one and the
other points have degree three. Above one the corresponding
degrees are one and two.

If \(D=2\) equation \eqref{evenbound} gives \(a=0,b=c=1\).
The two functions have the same double pole and the same two
simple zeros. They are proportional. Each has one finite branch
value, equal to one, so the proportionality constant is one.
This proves the desired equality in that case. It remains to
exclude \(D>2\).

\section{The modular subgroup and a short trace}\label{shorttrace}
We continue with \(D>2\) and the conclusions of
Section~\ref{qproj}. The exact multiplicities obtained there
impose a strong restriction on the covering defined by \(s\).
We first explain why an appropriately short hyperbolic element
would give a contradiction, then construct such an element
directly in the coset action.

\subsection{Uniformizing the second map}
Set
\[
      \mathcal G=\PSL_2(\Z),\quad
      S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
      A=\begin{pmatrix}0&-1\\1&1\end{pmatrix}.
\]
We use the same symbols for the projective classes. The group
is the free product of the cyclic groups generated by \(S,A\)
of orders two and three, respectively. The quotient of
\(\HH\) by this group, with elliptic stabilizers retained,
is the line with two marked points \(1,0\) of orders two and
three and with the cusp removed. The covering coordinate is
\(j/1728\), which we write as \(J\colon\HH\to\C\). See
\cite[Chapters 1--2]{DS}.

For the covering theory of Riemann surfaces we use
\cite[Chapter 1]{Forster}. The inverse branches of \(s\)
over \(U\) have transitive
permutation monodromy. A small loop about zero acts with cycle
lengths one and three, and a loop about one with lengths one and
two. The action thus factors through the modular group by this
presentation. A sheet stabilizer gives an index-\(D\) subgroup
\(\Gamma\le\mathcal G\). More explicitly one removes the
elliptic orbits from \(\HH\) and takes the covering defined by
this subgroup. The monodromy on the \(D\) sheets agrees with
that of \(s\). Filling in the finite punctures by their local
power maps identifies the punctured \(z\)-sphere
\[
        \PP^1_z\setminus s^{-1}(\infty)
                \simeq \Gamma\backslash\HH
\]
with the following stabilizers. There are \(2-a\) marked
points of order three and \(2-2b\) of order two, exactly at
the designated points of Section~\ref{qproj}. At the unmarked
points the stabilizer is trivial. Write \(q_\Gamma\) for
the quotient from \(\HH\) to this punctured sphere, so
\(s\circ q_\Gamma=J\).

\begin{lem}\label{lift}
There is a holomorphic nonconstant map \(F\colon\HH\to\HH\) and
a homomorphism \(\rho\colon\Gamma\to\mathcal G\) such that
\[
     J\circ F=t\circ q_\Gamma,\qquad
                  F(\gamma z)=\rho(\gamma)F(z).
\]
For every \(\gamma\in\Gamma\), using determinant-one integral
lifts to take traces, we have
\begin{equation}\label{tracecong}
            \tr\rho(\gamma)\equiv\pm\tr\gamma\pmod p .
\end{equation}
\end{lem}
\begin{proof}
The two maps have the same pole set, so \(t\circ q_\Gamma\)
has no poles on \(\HH\). Its local degrees over zero are
divisible by three and over one are divisible by two. Indeed
where the original multiplicity of \(t\) lacks the indicated
factor, the point has the corresponding projective inertia
order, hence is a marked point of that order for \(q_\Gamma\).
The additional local degree supplies the factor.

Take a local inverse of \(J\) at a general value of the
composite and continue it along paths. Away from the preimages
of \(0,1\) it continues by ordinary covering theory. Around
each such preimage the local multiplicity just proved makes
the local monodromy trivial and gives holomorphic extension
by the power map description. Since \(\HH\) is simply connected,
the inverse branch gives the desired global lift \(F\).
Two such lifts differ by a unique modular transformation, as
is seen first on a small disc away from the elliptic orbits and
then by continuation. Applying this to \(F\circ\gamma\) gives
the asserted homomorphism.

For the last assertion choose a general base point and a path
to its translate by \(\gamma\) avoiding the inverse images
where either parameter takes \(0\) or \(1\). The excluded set
is discrete, so such a path exists. On the \(z\)-sphere the
path projects to a closed loop. The projective level-\(p\)
monodromies on the two parameter lines are reductions of the
modular transformations given by the endpoints of the two
lifts, namely \(\gamma,\rho(\gamma)\), up to the choices of
frames. This follows from the full-level description in
Section~\ref{modular}. Using inverses instead of these deck
transformations leaves the traces unchanged. The projective
congruence on the function field identifies the actions on
the common open by conjugation in \(\PGL_2(\Fp)\). One may
shrink the open for the section of the label cover, avoiding
finitely many additional points along the path. Two
determinant-one matrices conjugate projectively differ after
conjugation by a scalar of square one. Taking traces gives
\eqref{tracecong}.
\end{proof}

\subsection{Strict contraction}
The lift \(F\) cannot be an automorphism when \(D>2\). Otherwise
\(\rho(\Gamma)=F\Gamma F^{-1}\) as a discrete group of
hyperbolic isometries. Its covolume equals that of \(\Gamma\),
so its index in \(\mathcal G\) is \(D\). The induced map
from the corresponding quotient to the modular orbifold then
has degree \(D\). On the other hand its underlying holomorphic
map is \(t\), of degree two. The degrees can be read on a
general fibre away from all special points.

By the strict form of Schwarz--Pick, \(F\) decreases hyperbolic
distance strictly between any two distinct points. If \(\gamma\)
is hyperbolic, take a point on its axis and its translate. By
equivariance the displacement of the images bounds the translation
length of \(\rho(\gamma)\) from above. Thus the translation
length has strictly decreased. A determinant-one lift of a
hyperbolic element of length \(d\) has absolute trace
\(2\cosh(d/2)\), as is also seen by diagonalizing over \(\R\).
An elliptic, parabolic or identity element has absolute trace
at most two. These standard hyperbolic facts are discussed in
\cite{Beardon}. We conclude
\[
                       |\tr\rho(\gamma)|<|\tr\gamma|.
\]
Since the traces are integers, this contradicts
\eqref{tracecong} as soon as
\begin{equation}\label{short}
                     2<|\tr\gamma|<p/2 .
\end{equation}

\subsection{The coset calculation}
We construct \(\gamma\) satisfying \eqref{short} using only
the cycle counts already obtained.  In the right action on
\(\Gamma\backslash\mathcal G\), \(S,A\) have
\[
             n_2=2-2b,\qquad n_3=2-a
\]
fixed cosets, respectively. If the loop of order three
corresponds to \(A^{-1}\) the count is unchanged.  Let \(m\)
be the number of three-cycles of \(A\). By \eqref{evenbound},
with equality,
\[
     m=(D-n_3)/3=4-a-2b-2c,\quad 1\le m\le4,\quad n_2+n_3\ge m .
\]
Here \(m>0\) because \(D>2\) and \(n_3\le2\). A word fixing
any coset is conjugate to an element of \(\Gamma\), with the
same absolute trace.

Represent a three-cycle as a vertex with three slots in cyclic
order. Pair slots interchanged by \(S\), allowing loops and
multiple edges. A slot fixed by \(S\) is called a leaf of the
first kind. A slot paired by \(S\) with an \(A\)-fixed coset
is a leaf of the second kind. Every \(A\)-fixed coset occurs
in such a pair, since otherwise there would be an orbit of
one or two cosets, contradicting transitivity for \(D>2\).
The two kinds thus give \(n_2+n_3\) leaves in all. At a leaf
a stabilizing element is respectively \(S\) or \(B=SAS\)
in the projective group. Use the lift
\[
                  B=\begin{pmatrix}1&-1\\1&0\end{pmatrix}.
\]

If two leaves occur at one vertex, order them so that the first
is sent to the second by \(A\). For their respective stabilizers
\(P,Q\) the product \(P A Q A^{-1}\) fixes the first slot.
Multiplication of the displayed matrices gives
\[
\begin{array}{c|cc}
 |\tr(P A Q A^{-1})|&Q=S&Q=B\\ \hline
 P=S&3&4\\
 P=B&4&5
\end{array}
\]
and all these values satisfy \eqref{short}.

Suppose instead no vertex has two leaves. Since \(n_2+n_3\ge m\),
each vertex has exactly one. The two remaining slots at each
vertex give a connected cycle, including the possibilities of
a loop or a doubled edge. Traverse the cycle, starting at an
incoming slot. At each vertex choose the sign \(e=1\) or \(-1\)
for which \(A^e\) sends the incoming slot to the outgoing one
and follow the edge by \(S\). The product of the resulting
\(m\) steps \(A^e S\) fixes the starting slot.  Up to signs
and simultaneous conjugation by \(\operatorname{diag}(1,-1)\)
the two step matrices are
\[
                   \begin{pmatrix}1&0\\1&1\end{pmatrix},
                   \qquad \begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
If both signs occur the trace is between three and seven.
In fact a word with one occurrence of one letter and \(j\)
of the other has trace \(2+j\), using cyclic invariance.
The remaining possibility has two occurrences of each letter,
with trace six for two adjacent pairs and seven for alternation.

It remains that every step has the same sign \(e\). Choose the
starting vertex to have a leaf of the second kind, possible
since \(n_3>0\).  The leaf is reached from the incoming slot
by \(A^{-e}\). Thus the two elements
\[
                   (A^e S)^m,\qquad A^{-e}BA^e
\]
stabilize the incoming slot. The product of the second with
the first or its inverse has absolute trace \(|1\pm3m|\).
Indeed for \(e=1\) the upper right entry of \(A^{-1}BA\)
is \(-3\). For \(e=-1\) the lower left entry of \(ABA^{-1}\)
is \(3\), and in either case the conjugate of \(B\) has trace
one. Use trace four for \(m=1\) and absolute trace \(3m-1\)
for \(m\ge2\).

For \(m\le3\) we have obtained \eqref{short} for every \(p\ge19\).
If \(m=4\) then \(a=b=c=0,\ D=14,\ r=2\).
At \(p=19\), the necessary bound in \eqref{boundsD} would imply
\[
             2\le14(13/114+4/3420)<2,
\]
which is impossible. Thus \(p\ge23\) in this case and
\(11<p/2\). This supplies the last required trace. The
contradiction to strict contraction excludes \(D>2\) and
completes the proof of Theorem~\ref{quadratic}.

\section{From modular curves to a list of rational maps}\label{assembly}
\subsection{Geometric isogenies}
We first add back the pairs omitted in the proof of
Theorem~\ref{large}. Suppose \(E/\Q\) has no CM and is
geometrically isogenous to \(E'/\Q\), with \(j(E)\ne j(E')\).
The group \(\Hom_{\Qbar}(E,E')\) is free of rank one. For
example, composing with a fixed geometric isogeny back embeds
this group in \(\End_{\Qbar}(E)=\Z\). Let \(f\) be a generator.
Then \(\ker f\) is cyclic, by the division argument used in
Lemma~\ref{persists}. The Galois action on \(f\) is through signs,
so the kernel is Galois stable despite the possible field of
definition of \(f\).

Since \(\deg f>1\), any prime \(q\) dividing its degree gives
a unique subgroup of order \(q\) in the cyclic kernel. Thus
\(E\) admits a rational cyclic \(q\)-isogeny. The theorem of
Mazur \cite{Mazur} gives a finite list of possible \(q\), all
at most \(163\).  Each first parameter therefore arises on a
fixed modular curve
\begin{equation}\label{extra}
                         X_0(q)\longrightarrow\PP^1_t .
\end{equation}
The map has degree \(q+1\ge3\), since the cyclic subgroups of
order \(q\) on a general elliptic curve are exactly the
\(q+1\) lines in the \(q\)-torsion, all preserved individually
by the two signs. This list of maps is independent of the
heights and of the prime of congruence.  The latter prime need
not divide \(\deg f\).

\subsection{Rational points on the fixed curves}
We use the following basic height estimates.  Write \(H([u:v])\)
for \(\max(|u|,|v|)\) on primitive integral coordinates. For a
nonconstant rational map \(f\colon\PP^1\to\PP^1\) of degree \(d\)
over \(\Q\), one has
\begin{equation}\label{morphismheight}
              H(f([u:v]))\asymp_f H([u:v])^d.
\end{equation}
Indeed write \(f=[B:A]\) with relatively prime integral homogeneous
forms of degree \(d\). Their maximum absolute value on the
unit square boundary is bounded above and bounded away from
zero by compactness.  Their values at primitive integral
coordinates have gcd bounded in terms of the forms. To see this,
work on each affine chart, using the polynomial B\'ezout identity
over \(\Q\).  Clearing denominators and homogenizing gives integer
multiples of powers of \(u\) and \(v\) in the homogeneous ideal
\((A,B)\). Since \(u,v\) are coprime these identities imply the
claimed bound on the gcd. Together they give \eqref{morphismheight}.

If \(C/\Q\) is a smooth projective geometrically integral curve
of genus one and \(\pi:C\to\PP^1\) is a nonconstant morphism,
then
\begin{equation}\label{genusone}
   \#\{P\in C(\Q):H(\pi(P))\le T\}\ll_{C,\pi}(1+\log T)^{O_C(1)} .
\end{equation}
We may choose a rational point as origin, since otherwise the
count is zero. The canonical height is bounded by a constant
multiple of \(1+h(\pi(P))\). Indeed, a sufficiently large
multiple of \(\pi^*\cO(1)\) minus the origin has positive degree,
hence a height bounded below, and the symmetric height for the
origin differs from its canonical height by \(O(1)\). Use the
height machine and the Mordell--Weil and canonical height theorems
\cite[Chapters VIII and IX]{Silverman}.  On the free part of
\(C(\Q)\) the canonical height is a positive definite quadratic
form and the torsion part is finite, proving \eqref{genusone}.
For genus at least two we use Faltings' theorem.  These estimates
allow separate constants for each member of any fixed finite
list of covers.

There are only finitely many rational CM invariants, by the
class-number-one theorem and complex multiplication
\cite[Chapter II]{Advanced}. The finiteness alone is used.
The two extra-automorphism invariants are among them.

\subsection{The combined estimate}
For fixed \(\lambda,\beta>0\), let \(\mathcal T(X)\) be the set
of \(t=j/1728\) at first height \(H(t)\le C_2 X^\lambda\)
for which either comparison fails to be rigid at some prime
\(p\ge19\), with partner height \(H(j(E'))\le C_3X^\beta\).
Here and below, failure of projective rigidity means different
invariants, and failure of linear rigidity means different
rational isomorphism classes. The constants \(C_2,C_3>0\)
are fixed.

\begin{thm}\label{projected}
For any \(u,v>0\) satisfying \eqref{uv}, there exist finitely
many rational functions \(f_i\in\Q(z)\), each of degree at
least three, such that
\begin{equation}\label{projectedbound}
 \#\left(\mathcal T(X)\setminus
          \bigcup_i f_i(\PP^1(\Q))\right)
                     \ll X^{2u+v}.
\end{equation}
The functions and implied constant may depend on the fixed
exponents and height constants. If one seeks only the assertion
for non-geometrically-isogenous pairs with both invariants away
from \(0,1728\), the same functions arising from the fixed-level
calculation suffice, without the maps in \eqref{extra}.
\end{thm}
\begin{proof}
Remove the finitely many rational CM invariants in the first
coordinate. Theorem~\ref{involutioncount} and the discussion
following it absorb all special partners with invariant \(0\)
or \(1728\) and all linear failures with the same invariant.
Indeed, choose the exponent of that theorem so small that after
replacing the height by \(O(X^\lambda)\) its contribution is
\(O(X^{2u+v})\).

If the two invariants are distinct and the curves are geometrically
isogenous, the maps \eqref{extra} suffice. Otherwise take the
given projective congruence or the projectivization of the linear
one. Proposition~\ref{primebound} gives \(p\le(\log X)^A\) for
some fixed \(A\) and all sufficiently large \(X\).
Take \(B>\max(\lambda,\beta)\) in Theorem~\ref{large} and
choose \(0<\ep<2u+v\). That theorem counts the pairs for all
primes above a fixed threshold, hence bounds the number of their
first coordinates. For the finitely many remaining levels apply
Proposition~\ref{rect}. Their fixed lists together with
\eqref{extra} form a single finite list.

Positive-genus curves on this list contribute at most a fixed
power of \(1+\log X\), by \eqref{genusone} and Faltings. A
genus-zero curve with a rational point is a projective line
over \(\Q\). In the fixed-level list its first projection cannot
have degree two, for the two nonconstant functions on this line
would satisfy Theorem~\ref{quadratic}, contrary to \(s\ne t\)
at a general point. The maps in \eqref{extra} have degree at
least three already. Thus we are left with the maps in
\eqref{projectedbound}. A bounded interval of \(X\) can be
included by increasing the constant, since the set of first
parameters of bounded height is finite.
\end{proof}

It is useful to separate the fixed list from the count in
\eqref{projectedbound}. Replacing each image there immediately
by its cardinality in a box would suffice for rational
invariants. That replacement would lose information needed
in the integral problem. For a first invariant given by a
rational function we will be able to estimate all the
integral models above its image together.

\section{Counting and weighting rational invariants}\label{rational}

\subsection{Optimizing the two scales}
Define
\[
 r(\lambda,\beta)=\sqrt{\lambda\beta/760},\qquad
 \theta(\lambda,\beta)=\frac{\lambda}{8}
                          +\frac{31}{16}r(\lambda,\beta).
\]
If \(r(\lambda,\beta)<2\lambda\), then, for every fixed
\(\ep>0\), the conclusion of Theorem~\ref{projected} is valid
with the upper bound
\begin{equation}\label{offlist}
                          O(X^{\theta(\lambda,\beta)+\ep}).
\end{equation}
Indeed, for \(u\) just to the right of \(r(\lambda,\beta)\),
take \(v\) just to the right of \((2\lambda-u)/16\). Then
\(2u+v\) approaches \(\theta(\lambda,\beta)\) from above.
Conversely, by the second condition in \eqref{uv},
\[
             2u+v>\lambda/8+(31/16)u.
\]
This gives the infimum within the two-scale argument. For
\(r(\lambda,\beta)\ge2\lambda\) the infimum is \(2r(\lambda,\beta)\)
by taking \(v\) arbitrarily small. In the ranges used below the
first formula applies.

A fixed map of degree \(d\) on the list in
Theorem~\ref{projected} accounts for \(O(X^{2\lambda/d})\) first
parameters. In fact \eqref{morphismheight} bounds the height on
the source by \(O(X^{\lambda/d})\), and a count of integer
coordinates suffices. In particular, when \(r(\lambda,\beta)<2\lambda\),
\begin{equation}\label{jranges}
 \#\mathcal T(X)\ll_{\ep}
 X^{2\lambda/3}+X^{\theta(\lambda,\beta)+\ep}.
\end{equation}
There is no \(\ep\) attached to the first exponent.

For \(\lambda=1\) the condition that the first term dominate for
some positive \(\ep\) is
\[
                  \beta<760\left(\frac{26}{93}\right)^2.
\]
For a power saving over the ambient count the corresponding
condition is
\[
                  \beta<760\left(\frac{30}{31}\right)^2.
\]
In particular one can take \(59\) in the first range and
\(700\) in the second. For clarity, the following choices
satisfy the strict inequalities in \eqref{uv}.
\[
\begin{array}{c|cc|cc}
 \beta&u&v&u+16v&2u+v\\ \hline
 59&0.279&0.108&2.007&0.666\\
 700&0.960&0.070&2.080&1.990
\end{array}
\]
The entries are exact terminating decimals. For example
\(760(0.279)^2>59\) and \(760(0.960)^2>700\).
This proves the unconditional rational upper bounds of
Theorems~\ref{sharp} and \ref{long}.

\subsection{Weights in the integral count}
We turn to \(\mathcal W(X)\). The two axes account for
\(O(X^{1/2})\) equations altogether, irrespective of any
congruence. Off the axes we can change the first parameter to
\begin{equation}\label{ratio}
                    w=\frac{b^2}{a^3}=\frac{4(1-t)}{27t}.
\end{equation}
This is a fractional linear change, so \(H(w)\asymp H(t)\).
The point of the change is that scaling \((a,b)\) by
\((m^2,m^3)\) leaves \(w\) fixed. This scaling also includes
quadratic twists, which are to be counted individually in the box.

\begin{lem}\label{weight}
For any nonzero rational \(w\), the number of pairs in
\(\mathcal W(X)\) off the axes with ratio \(w\) satisfies
\[
                   \#\{(a,b)\}\ll (X/H(w))^{1/6}
\]
with an absolute constant.
\end{lem}
\begin{proof}
Call a pair primitive for this scaling if no prime \(\ell\)
satisfies both \(\ell^2\mid a\) and \(\ell^3\mid b\).
Division by common powers produces a primitive pair. Its
absolute coordinates are uniquely determined by \(w\).
In fact at a fixed \(\ell\) all the integral solutions of
\[
              2\ord_\ell b-3\ord_\ell a=\ord_\ell w
\]
differ by integer multiples of \((2,3)\) in the coordinates
\((\ord_\ell a,\ord_\ell b)\). There is a unique least
nonnegative solution in this ordering. This solution gives
the primitive valuations. The sign of \(a\) is fixed by
\(w\), and \(b\) has at most two signs. The primitive value
of \(\max(|a|^3,b^2)\) is at least \(H(w)\), since reducing
the quotient can only decrease its height. Each positive
integer scale \(m\) multiplies that maximum by \(m^6\).
\end{proof}

The crude procedure of multiplying every count on the first
line by \(X^{1/6}\) incurs two losses. For a fixed cubic map
it would allow a bound of order \(X^{5/6}\) for the equations
on the image. For the parameters outside the fixed list it
would require an exponent less than \(1/3\) in
\eqref{offlist} to save over \(X^{1/2}\). We address these
issues separately. On fixed images we will exploit the
square class of the numerator in \eqref{ratio}. On their
complement we will use the full weight of Lemma~\ref{weight}
together with the freedom to vary \(\lambda\).

\section{Integral equations above a fixed rational map}\label{fixedintegral}

\begin{thm}\label{mapweight}
Let \(B,A\) be relatively prime integral binary forms of the
same degree \(d\ge3\). The number of pairs \((a,b)\) in
\(\mathcal W(X)\) with \(ab\ne0\) such that
\begin{equation}\label{mapratio}
            \frac{b^2}{a^3}=\frac{B(u,v)}{A(u,v)}
            \qquad\text{for some }[u:v]\in\PP^1(\Q)
\end{equation}
is \(O_{A,B}(X^{1/2})\).
\end{thm}

In the statement and proof, relative primality is over \(\Q\).
A common constant can always be removed. A zero of either form
does not contribute. Since the change in \eqref{ratio} preserves
degrees, Theorem~\ref{mapweight} applies directly to each fixed
rational map left by Theorem~\ref{projected}.

\subsection{The easy degrees}
Choose primitive integral coordinates \(u,v\) and group them by
\[
                Y\le\max(|u|,|v|)<2Y,\qquad Y=2^i,\quad i\ge0 .
\]
By \eqref{morphismheight}, \(H(w)\asymp Y^d\) and
\(Y\ll X^{1/d}\). The \(O(Y^2)\) parameter pairs in this interval
supply at most
\[
                    O(X^{1/6}Y^{2-d/6})
\]
equations by Lemma~\ref{weight}. For \(4\le d<12\) the last
dyadic interval dominates, giving \(O(X^{2/d})\). For \(d=12\)
we get \(O(X^{1/6}\log(2X))\), and for \(d>12\) the first
interval dominates. These all imply the theorem.

\subsection{A stronger weight in degree three}
For the rest of the proof suppose \(d=3\). Write \(\sfpart(n)\)
for the positive squarefree part of a nonzero integer \(n\),
so that \(|n|/\sfpart(n)\) is a square. Put
\[
                 k=\sfpart(B(u,v)).
\]
We claim that a parameter giving any equation in the box has
\begin{equation}\label{kw}
       k\ll X^{1/3}/Y,\qquad
       \#\{(a,b)\text{ at this parameter}\}
                      \ll X^{1/6}Y^{-1/2}k^{-1/2}.
\end{equation}
In fact, reduce \(B(u,v)/A(u,v)\) to \(B_0/A_0\) and write
\[
                  b^2=B_0h_0,\qquad a^3=A_0h_0
\]
for a common nonzero integer \(h_0\). The coprimality of
\(A_0,B_0\) gives integrality. At any prime occurring to odd
order in \(B_0\), the first equality requires odd order in
\(h_0\), and the second requires that order to be a multiple
of three. Consequently
\[
                         |h_0|\ge\sfpart(B_0)^3\gg k^3 .
\]
For the last step recall the bounded gcd in the proof of
\eqref{morphismheight}. Dividing an integer by a divisor of
bounded size changes its squarefree part by at most a bounded
factor in either direction. Thus even the primitive pair for
the scaling of Lemma~\ref{weight} has maximum at least a constant
times \(Y^3k^3\). This proves both assertions of \eqref{kw}.

\subsection{A rational factor of odd multiplicity}
Suppose \(B\) is reducible over \(\Q\). A binary cubic with a
rational factor has a linear factor of odd multiplicity. Indeed
if its given linear factor has multiplicity two, the remaining
degree is one and belongs to a different factor. Write
\(B=L^e C\) with \(L\) primitive linear over \(\Z\),
\(e=1\) or \(3\), and \(C\) an integral form prime to \(L\).
The gcd of \(L(u,v)\) and \(C(u,v)\) is bounded for primitive
\((u,v)\), by the same homogeneous B\'ezout argument as before.
This holds also when \(C\) is constant. Writing \(m=L(u,v)\),
it follows that
\[
                      j_0=\sfpart(m)\ll k.
\]
Indeed a prime lost from \(\sfpart(m)\) on multiplying by \(C\)
must divide this bounded gcd.

For fixed \(m\), \(|m|\ll Y\), the line \(L(u,v)=m\) accounts
for \(O(Y)\) possible pairs, by solving for one coordinate. For
fixed \(j_0\) there are \(O((Y/j_0)^{1/2})\) possible nonzero
values of \(m\), using both signs. On summing over parameters
which can contribute, \eqref{kw} gives
\begin{align*}
 \sum k^{-1/2}
   &\ll Y\sum_{1\le j_0\ll X^{1/3}/Y}
                 j_0^{-1/2}(Y/j_0)^{1/2}\\
   &\ll Y^{3/2}\log(2+C_4 X^{1/3}/Y)
\end{align*}
for a fixed \(C_4>0\). Thus the interval costs at most
\[
                  O\big(X^{1/6}Y\log(2+C_4 X^{1/3}/Y)\big).
\]
There is no logarithmic loss in the final sum. If \(Y_{\max}\)
is the greatest dyadic number below a suitable fixed multiple
of \(X^{1/3}\), write \(Y=2^{-i}Y_{\max}\). Then the factor
in the logarithm is \(O(2^i+2)\). The series
\(\sum_{i\ge0}2^{-i}(1+i)\) converges, giving \(O(X^{1/2})\).

This proof includes highly ramified cubic maps, for instance
a cube of a fractional linear function. It uses the cutoff
on \(k\) in \eqref{kw} as well as the weight. For an irreducible
numerator there is a stronger estimate for the weight averaged
over all primitive parameters, without that cutoff.

\section{Square divisors of an irreducible binary cubic}\label{squaredivisors}

Let \(B\) be a fixed irreducible binary cubic over \(\Q\)
with integral coefficients. The following weighted estimate
completes the proof of Theorem~\ref{mapweight}.
\begin{prop}\label{cubicsum}
For every \(Y\ge1\),
\[
 \sum_{\substack{Y\le\max(|u|,|v|)<2Y\\(u,v)\in\Z^2,\ \gcd(u,v)=1}}
              \frac{1}{\sqrt{\sfpart(B(u,v))}}\ll_B Y^{3/2}.
\]
\end{prop}

\subsection{Projective roots modulo squares}
For \(m>1\) let \(\rho(m)\) be the number of pairs modulo \(m\)
which solve \(B(u,v)\equiv0\bmod m\), generate the unit ideal
modulo \(m\), and are counted up to common multiplication by a
unit. Put \(\rho(1)=1\). We first show
\begin{equation}\label{rho}
                        \sum_{q\le Q}\rho(q^2)\ll_B Q
                        \qquad(Q\ge1).
\end{equation}

Let \(F(T)=B(T,1)\), and let \(K\) be the cubic number field
generated by a root \(\alpha\) of \(F\). The leading coefficient
of \(F\) is nonzero, by irreducibility. Exclude finitely many
primes, including the divisors of this coefficient and the
discriminant, so that for every remaining prime \(\ell\)
\begin{equation}\label{goodrho}
 \rho(\ell^n)=\#\{\mathfrak p\subset\cO_K:
     \mathfrak p\text{ prime of norm }\ell\}
             \qquad(n\ge1).
\end{equation}
In detail, if the leading coefficient is \(c\), then
\(c\alpha\) is integral. Exclude also the primes dividing
the index of \(\Z[c\alpha]\) in \(\cO_K\). Factoring the
minimal polynomial of \(c\alpha\) modulo \(\ell\) counts
degree-one primes by its distinct linear factors. Multiplication
of the variable by \(c\) is invertible at the remaining primes.
There is no root at infinity, and each root in the affine
chart lifts uniquely by Hensel's lemma. This gives
\eqref{goodrho}. We use here and below standard facts on ideals,
units and local fields as in \cite[Chapters I and II]{Neukirch}.

For each excluded prime \(\ell\) one still has
\[
                         \sup_n\rho(\ell^n)<\infty .
\]
Indeed, either \(u\) or \(v\) is a unit, so two affine charts
suffice. On either chart let \(f\) be the polynomial there.
Separability gives \(P f+Q_1 f'=D\) for integral polynomials
\(P,Q_1\) and a nonzero integer \(D\). If \(f(x)\equiv0\bmod
\ell^n\) for \(n>2e\), \(e=\ord_\ell D\), then
\(\ord_\ell f'(x)\le e\). Strong Hensel lifting gives a true
root in \(\Z_\ell\) congruent to \(x\) modulo \(\ell^{n-e}\).
There are at most three true roots, and at most \(\ell^e\)
possible residue classes modulo \(\ell^n\) near each one.
The finitely many smaller \(n\) pose no problem.

We give the ideal count needed to average \eqref{goodrho}.
There are \(O_K(Q)\) integral ideals of norm at most \(Q\).
For each class fix an integral ideal in the inverse class.
Multiplying by this fixed ideal gives a principal integral
ideal of norm \(O_K(Q)\). A generator \(z\) can be chosen
with
\[
           |\sigma z|\ll_K |N_{K/\Q}z|^{1/3}
                  \quad\text{for every embedding }\sigma.
\]
In fact the logarithms of the absolute values, after subtracting
\((\log|N_{K/\Q} z|)/3\) from each coordinate, lie in the
hyperplane with weighted sum zero, using weight two for a
complex pair. By Dirichlet's unit theorem they can be moved
into a bounded fundamental region by multiplication by a unit.
All such \(z\) lie in a box of side \(O_K(Q^{1/3})\) in the
lattice of integers of \(K\), of real dimension three. The
lattice point count and finiteness of the class group prove
the assertion.

By the Chinese remainder theorem \(\rho\) is multiplicative.
For \(q\) supported at the good primes, \(\rho(q^2)\) is
bounded by the number of ideals of norm \(q\). For each
\(\ell^a\Vert q\) choose one prime of norm \(\ell\) in
\eqref{goodrho}, use its \(a\)-th power, and multiply these
powers. Distinct choices give distinct ideals. For general
\(q\), separate off a factor \(b\) supported at the excluded
primes. The contribution of this \(b\) to \eqref{rho} is at
most \(O_B(\rho(b^2)Q/b)\). The sum of \(\rho(b^2)/b\) over
these \(b\) converges by the boundedness just proved and the
finiteness of the excluded set. This proves \eqref{rho}.

\subsection{An angular estimate}
We retain only primitive vectors in the range of
Proposition~\ref{cubicsum}. Group their values into dyadic
intervals
\[
                 S\le |B(u,v)|<2S,\qquad 1\le S\ll_B Y^3 .
\]
There are no zero values. The directions of the vectors in one
interval lie in the set
\[
     \{\xi\in\R^2:\|\xi\|_2=1,\quad |B(\xi)|\le 2S/Y^3\}.
\]
This is covered by a bounded number of arcs of total length
\(O_B(S/Y^3)\). Indeed a real zero on the unit circle is
simple, since the corresponding projective root is simple
and the circle is transverse to the radial line. The bound
follows locally from a derivative bounded away from zero, and
on the complement of the root neighborhoods from compactness.

Fix a projective root modulo \(q^2\). If two of our vectors
reduce to that root, their determinant is divisible by \(q^2\).
If it vanishes, primitivity says that the vectors agree up to
sign. Otherwise, writing \(\phi\) for their angle, we have
\[
               q^2\le |\det|\ll Y^2|\sin\phi|.
\]
The number of directions in an arc of length \(L\), allowing
both signs, is thus \(O(1+LY^2/q^2)\). This bound also holds
when \(q^2\) exceeds the maximum possible nonzero determinant,
since only one direction modulo sign can then occur. Summing
over the bounded number of arcs, each root contributes
\begin{equation}\label{arcs}
                    O_B(1+S/(Yq^2))
\end{equation}
vectors. For \(q=1\) the same statement uses the integer
determinant bound without a congruence.

\begin{proof}[Proof of Proposition~\ref{cubicsum}]
Write \(|B(u,v)|=kq^2\) with \(k\) squarefree. The summand is
at most \(q/\sqrt S\). We may enlarge the resulting sum by
allowing every square divisor \(q^2\) of the value, instead
of just the greatest one. By \eqref{arcs} the sum for a given
\(S\) is bounded by a constant times
\[
       \frac{1}{\sqrt S}\sum_{q\le\sqrt{2S}}
                    q\,\rho(q^2)\left(1+\frac{S}{Yq^2}\right).
\]
By \eqref{rho},
\(\sum_{q\le T} q\rho(q^2)\ll T^2\) and, by dyadic summation,
\(\sum_{q\le T}\rho(q^2)/q\ll\log(2T)\). The bound becomes
\[
          O_B\left(\sqrt S\left(1+\frac{\log(2S)}{Y}\right)\right)
                                =O_B(\sqrt S).
\]
The last estimate uses \(S\ll_B Y^3\) and \(Y\ge1\). Summing
over dyadic \(S\) proves the proposition.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{mapweight}]
For the remaining case of irreducible cubic numerator, apply
Proposition~\ref{cubicsum} to \eqref{kw}. The interval indexed
by \(Y\) contributes
\[
                    O(X^{1/6}Y^{-1/2}Y^{3/2})=O(X^{1/6}Y).
\]
Since \(Y\ll X^{1/3}\), the sum is \(O(X^{1/2})\) as required.
\end{proof}

\section{Varying the first height in the integral box}\label{box}

The estimates for fixed covers can now be separated from
\eqref{offlist}. One must take care that the constants in
the latter bound may depend on \(\lambda\). We therefore
partition the first heights into a fixed finite number of
ranges. The weights change in each range, as do the two
auxiliary prime scales.

\begin{prop}\label{betterbox}
For \(28\le\beta\le101\) and any fixed \(\ep>0\),
\[
 \#\Bexc_\cup(X,X^\beta)\ll_{\beta,\ep}
      X^{1/2}+X^{\,1/8+(31/16)\sqrt{\beta/760}+\ep}.
\]
In particular the sharp upper bound holds throughout
\(\beta<760(6/31)^2\), including the smaller positive
exponents by monotonicity.
\end{prop}

\begin{proof}
The axes have already been counted. For the other equations
one has \(H(t)\ll X\) by \eqref{ratio}. Parameters of height
at most \(X^{3/20}\) require at most
\[
               O(X^{3/10+1/6})=O(X^{7/15})
\]
equations by Lemma~\ref{weight} and the trivial count of
rational numbers. This estimate does not use any information
on partners.

Choose a partition of \([3/20,1]\) into finitely many
intervals of length at most \(\eta\), where \(0<\eta<3\ep\)
is fixed. For each right endpoint \(\lambda\) we use a range
\[
                 X^{\lambda-\eta}<H(t)\le C_5 X^\lambda ,
\]
where \(C_5\ge1\) is a fixed constant large enough to cover
the original box. At every endpoint
\(\beta<3040\lambda\), so \(r(\lambda,\beta)<2\lambda\).
Apply \eqref{offlist} with \(\ep/2\). Every map occurring at
one of these endpoints costs \(O(X^{1/2})\) equations by
Theorem~\ref{mapweight} after the change \eqref{ratio}.
We can count its contribution in the entire box. All maps
thus used form a fixed finite list, even when they differ
between intervals.

For parameters outside the list in one interval, multiply the
number in \eqref{offlist} by the maximum weight there, namely
\(O(X^{(1-\lambda+\eta)/6})\). This gives the bound
\(O(X^{F_\beta(\lambda)+\ep})\) with
\begin{align*}
 F_\beta(\lambda)
  &=\frac{1-\lambda}{6}+\frac{\lambda}{8}
                    +\frac{31}{16}\sqrt{\lambda\beta/760}\\
  &=\frac16-\frac{\lambda}{24}
                    +\frac{31}{16}\sqrt{\lambda\beta/760}.
\end{align*}
For \(3/20\le\lambda\le1\) and \(28\le\beta\le101\) the
derivative satisfies
\[
           F_\beta'(\lambda)
              =-\frac1{24}+\frac{31}{32}
                        \sqrt{\frac{\beta}{760\lambda}}>0 .
\]
Therefore the largest exponent comes from \(\lambda=1\).
The finite sum gives the displayed claim. Finally
\(F_\beta(1)<1/2\) is equivalent to
\(\beta<760(6/31)^2\), so in this range we can choose
\(\ep\) small enough to absorb the second term.
\end{proof}

In particular \(28<760(6/31)^2\). For \(\beta=55\) the
quantity \(F_{55}(1)\) is strictly smaller than \(13/20\),
as one sees by squaring the inequality
\((31/16)\sqrt{55/760}<21/40\). Thus
\[
                  \#\Bexc_\cup(X,X^{55})\ll X^{13/20},
\]
with room left in the height exponent if we only seek a
power saving. In general the comparison with the ambient
exponent gives
\[
                F_\beta(1)<5/6
          \quad\Longleftrightarrow\quad
                \beta<760(34/93)^2.
\]
This includes \(\beta=101\). For the specific saving in
Theorem~\ref{long}, take \(\beta=98\). Indeed
\[
        \frac{31}{16}\sqrt{\frac{98}{760}}
                       <\frac{419}{600}=\frac56-\frac1{100}-\frac18
\]
by squaring both sides. Hence choosing \(\ep\) sufficiently
small proves the integral part of Theorem~\ref{long}.
The same reasoning works with any fixed constant multiple of
\(X^\beta\) as the second height. This completes all the
unconditional upper bounds.

\section{Sharpness from two-isogenies}\label{lower}

\subsection{An explicit pair of maps of degree three}
Consider the curve with a marked rational point of order two
\[
       E\colon y^2=x^3+Ax^2+Bx,\qquad P=(0,0),\qquad
                              B(A^2-4B)\ne0.
\]
The quotient by \(\la P\ra\) has a model
\[
                E'\colon y^2=x^3-2Ax^2+(A^2-4B)x .
\]
For example the map is given away from \(x=0\) by
\[
        (x,y)\longmapsto
           \left(x+A+\frac Bx,\ y\left(1-\frac{B}{x^2}\right)\right).
\]
Substitution verifies the equation. The map extends to the
smooth projective models, sends the origin to the origin, and
has degree two by comparing the two \(x\)-coordinates. Both
the origin and \(P\) lie above the origin of the target.

The first invariant is
\[
                   j=256\frac{(A^2-3B)^3}{B^2(A^2-4B)}.
\]
Putting \(z=A^2/B\), we obtain
\begin{equation}\label{double}
        j=256\frac{(z-3)^3}{z-4},\qquad
        j'=16\frac{(z+12)^3}{(z-4)^2}.
\end{equation}
Both rational functions have degree three. Every rational
\(z\ne0,4\) can be used, by taking \(A=B=z\). For any odd prime,
the isogeny induces a linear congruence. Apart from finitely
many \(z\) the two invariants are distinct, either by
\eqref{double} or by the absence of a degree-two endomorphism
on a non-CM elliptic curve.

For sufficiently small fixed \(c>0\) use all such \(z\) with
\(H(z)\le cX^{1/3}\). Both invariants have height at most
\(X\), by \eqref{morphismheight}. There are \(\gg X^{2/3}\)
rational parameters even using only positive relatively prime
integer coordinates. Indeed among pairs of positive integers
at most \(T\) in each coordinate, the number with a common
divisor greater than one is at most
\(T^2\sum_{d\ge2}d^{-2}<T^2\), with a fixed strict saving.
Each first value in \eqref{double} occurs at most three times.
This proves the lower bound in \eqref{jsharp} for both
comparisons simultaneously. It also proves the same lower
bound at any partner height at least \(X\).

\subsection{A family inside the equation box}
Choose positive integers \(a,r\) satisfying
\[
                  a\le X^{1/3}/4,\qquad r\le X^{1/6}/4,
                  \qquad \gcd(a,r)=1,
\]
and set \(b=-r^3-ar\). Then \(|b|\le (1/64+1/16)X^{1/2}\).
The discriminant is nonzero because \(a>0\). The cubic is
strictly increasing on the real line, so the root \(r\) can
be recovered from the resulting equation. In particular the
pairs \((a,b)\) are distinct. The same common divisor bound
in this rectangle gives \(\gg X^{1/2}\) choices. Moreover
\(\gcd(a,b)=1\), since \(\gcd(a,r)=1\), so every equation is
minimal at primes at least five. Indeed \(c_4=-48a\) and
\(c_6=-864b\) cannot both be divisible by such a prime.

Translate the root to zero. This gives the coefficients
\[
                         A=3r,\qquad B=3r^2+a.
\]
The quotient above has coefficients \(-2A\) and \(A^2-4B\)
of sizes \(O(X^{1/6})\) and \(O(X^{1/3})\). The invariant
formula shows that \(H(j')\ll X\), with an absolute constant.
We may discard all CM first invariants, at a cost of
\(O(X^{1/6})\) equations by Lemma~\ref{weight} since neither
axis occurs. For every remaining equation this gives a partner
of distinct invariant and a linear congruence for every odd
prime. This proves the lower bound in \eqref{bsharp}, even for
any fixed partner exponent strictly greater than one.

These examples are consistent with the isogeny conclusion
expected in the Frey--Mazur conjecture. In particular the
sharp powers count a phenomenon that would remain even if the
conjecture were known for every prime under consideration.

\section{Removing the second height under abc}\label{abc}

\subsection{The hypothesis}
For \(s\in\Q\setminus\{0,1\}\) write \(s=c/d\) in lowest
terms with \(d>0\) and set
\[
   R(s)=\sum_{\ell\mid cd(d-c)}\log\ell .
\]
Here \(\ell\) is a positive rational prime. In this section
we assume the following inequality for every \(\delta>0\).
\begin{equation}\label{assumption}
               (1-\delta)h(s)\le R(s)+O_\delta(1)
                    \qquad(s\in\Q\setminus\{0,1\}).
\end{equation}
It is equivalent to the usual rational \(abc\) inequality
\cite[Chapter 12]{BG}.
Indeed, in the primitive triple \(c+(d-c)=d\), the greatest
absolute value is between \(H(s)\) and \(2H(s)\). Conversely,
each primitive nonzero triple summing to zero can be put
into this form, after permutation and change of signs.
The factor \(1-\delta\) corresponds to replacing \(1+\ep\)
in the customary upper bound for the logarithmic height by
its reciprocal on the other side. We give the reduction to
\eqref{assumption} explicitly, using the local principle of
\cite[Theorems 33.1 and 41.1]{PM}.

\subsection{The three contact orders}
Let \(\ell\nmid6p\), and suppose \(E'/\Q_\ell\) has invariant
\(j'=1728s\), \(s\notin\{0,1\}\). The three types of contact
of \(s\) with the branch values mean positive order of
\(s\), \(s-1\), or \(1/s\), respectively.

\begin{lem}\label{contact}
If the projective \(p\)-torsion of \(E'\) is unramified,
the corresponding positive orders are multiples of \(3,2,p\),
respectively.
\end{lem}
\begin{proof}
Write \(v=\ord_\ell\) with \(v(\ell)=1\). At a pole of \(s\)
the curve is a quadratic twist of a Tate curve with parameter
\(q\) satisfying \(v(q)=-v(j')=-v(s)\). We use Tate
uniformization \cite[Chapter V]{Advanced}. The twist only
changes the representation by a scalar character. On a Tate
curve the torsion is represented by \(p\)-th roots of unity
and \(q^{1/p}\) in the multiplicative uniformization. Inertia
fixes the roots of unity and acts by translations in the
upper triangular unipotent group. Trivial projective action
forces the translations to vanish. Thus \(q^{1/p}\) belongs
to the maximal unramified extension, whose value group is
\(\Z\). It follows that \(p\mid v(q)\).

Now assume \(v(j')\ge0\). Choose a short equation over
\(\Q_\ell\) with invariants \(c_4,c_6,\Delta\). The identities
\[
                   c_4^3=j'\Delta,\qquad
                   c_6^2=(j'-1728)\Delta
\]
show that, after choosing \(u^{12}=\Delta\), the change
\(x=u^2x_0,\ y=u^3y_0\) gives an integral short equation
of discriminant one over a finite extension. Reduction on
prime-to-\(\ell\) torsion is injective for this model
\cite[Chapter VII]{Silverman}. For inertia \(\sigma\), put
\(\zeta=\sigma(u)/u\in\mu_{12}\). In the new coordinates the
action on the reduced points is
\[
           (\bar x_0,\bar y_0)\longmapsto
                (\bar\zeta^2\bar x_0,\bar\zeta^3\bar y_0).
\]
Indeed one first lets \(\sigma\) act on the original point
and then divides by the same \(u^2,u^3\). The residue action
of inertia on the new coordinates themselves is trivial.

On \(E'[p]\) the inertia matrix has determinant one by the
Weil pairing, so projective triviality makes it \(I\) or
\(-I\). There is a reduced \(p\)-torsion point with both
coordinates nonzero. The forbidden axes and the origin
contain at most six points of a smooth short equation, whereas
there are \(p^2\) distinct reduced points. Comparing the
\(x\)-coordinate gives \(\bar\zeta^2=1\). Reduction on
\(\mu_{12}\) is injective, so \(u^2\) is inertia fixed.
Consequently
\[
                         v(\Delta)/6=v(u^2)\in\Z .
\]
The two identities for \(c_4,c_6\) now give
\(3\mid v(j')\) and \(2\mid v(j'-1728)\). As \(\ell\nmid6\)
these are precisely the required assertions at zero and one.
\end{proof}

\subsection{A radical bound uniform in the twists}
Consider a projective congruence with first parameter \(t\)
and second parameter \(s\), both in \(U(\Q)\). We can use the
first curve in \eqref{universal}, since twists preserve its
projective action. At any \(\ell\nmid6p\) where \(t\) has
none of the three contacts, this curve has good reduction,
and its \(p\)-torsion is unramified. Thus the primes not
covered by Lemma~\ref{contact} can be charged to \(R(t)\)
and \(\log(6p)\). If the first curve is given by an equation
of \(\mathcal W(X)\), we may instead charge the primes to
the nonzero integer \(6p(4a^3+27b^2)\).

For all other primes their contribution to \(R(s)\) is at
most
\[
        \frac13\log |c|+\frac12\log |d-c|
                         +\frac1p\log d
              \le (5/6+1/p)h(s)+O(1).
\]
Here the first term uses \(3\mid v(c)\) at a contact with
zero, the second uses \(2\mid v(d-c)\) at a contact with
one, and the last uses \(p\mid v(d)\) at a pole.
Since \(R(t)\le3h(t)+O(1)\), this proves
\begin{equation}\label{radical}
    R(s)\le (5/6+1/p)h(s)+L\log X+\log p+O(1),
    \qquad
    L=\begin{cases}
          3&\text{for }H(j(E))\le X,\\
          1&\text{for }(a,b)\in\mathcal W(X).
       \end{cases}
\end{equation}
The improved coefficient for the integral box uses
\(|4a^3+27b^2|\le31X\).

\subsection{Closing the height bound}
We only need to bound \(H(j(E'))\) for pairs which are not
geometrically isogenous. With \(\delta=1/100\), \eqref{assumption}
and \eqref{radical} imply
\begin{equation}\label{absorb}
     (13/114-1/100) h(s)\le L\log X+\log p+O(1),
\end{equation}
since \(1-5/6-1/19=13/114\). In either model \(h(t)\le
\log X+O(1)\). By Proposition~\ref{primebound},
\[
                     p\ll(1+\log X+\log p)^C .
\]
For all sufficiently large \(p\), the quantity \(\log p\)
is smaller than any specified positive multiple of
\(p^{1/C}\). Taking roots in the last inequality and absorbing
this term proves \(p\ll(1+\log X)^C\), with the bounded primes
included by increasing the constant. Substitution in
\eqref{absorb} gives
\[
          h(j(E'))\le \frac{L}{13/114-1/100}\log X
                                +O(\log(2+\log X)).
\]
The leading coefficient is strictly less than \(59\) when
\(L=3\), and strictly less than \(28\) when \(L=1\).
Thus all these pairs fall within the unconditional upper
bounds for sufficiently large \(X\).

The discarded cases are uniform with no height condition.
The finitely many CM first invariants cost \(O(1)\) in the
rational count and \(O(X^{1/2})\) in the box by the axes
and Lemma~\ref{weight}. The cases of a special partner or
a linear failure at the same non-CM invariant were counted
in Section~\ref{involutions}, with no partner height. Their
integral cost follows by multiplying that count by
\(O(X^{1/6})\). The geometrically isogenous pairs with
distinct invariants have first parameter in \eqref{extra}.
Positive-genus maps there contribute at most a power of
\(1+\log X\) first parameters, and the genus-zero maps
are covered by \eqref{morphismheight} and
Theorem~\ref{mapweight}. All lower bounds were unconditional.
This finishes the proof of Theorem~\ref{sharp}.

\section{Lifting the torsion maps at large primes}\label{lifting}

There is also a consequence in which one keeps the isogeny
examples and asks about the map on torsion itself. This
distinction is useful for interpreting the size of the
exceptional sets. For a comparison with questions on lifting
torsion maps on abelian varieties see \cite{PM}.

\begin{cor}\label{liftingclaim}
Fix \(B,\ep>0\). There is a number \(p_1(B,\ep)\) with the
following property. Outside \(O_{B,\ep}(X^\ep)\) rational first
invariants of height at most \(X\), for every model \(E/\Q\)
at the invariant, every \(p>p_1\) prime, and every \(E'/\Q\)
with \(H(j(E'))\le X^B\), the following hold.
\begin{enumerate}
\item Every linear congruence \(E[p]\to E'[p]\) is induced by
a rational isogeny.
\item Every projective congruence is induced by a geometric
isogeny with rational kernel. It is induced by a rational
isogeny after a possible quadratic twist of the target.
\end{enumerate}
Under \eqref{assumption} one may omit the bound \(X^B\),
with a cutoff and implied constant depending only on \(\ep\).
\end{cor}

The cutoff in this statement can grow when the requested
exception exponent decreases. In particular this does not
give a subpower bound at a prescribed fixed cutoff for the
nonisogenous pairs.

\begin{proof}
First remove the finitely many rational CM invariants and
those counted by Theorem~\ref{involutioncount}. At any
remaining invariant and any \(p\ge19\), the projective Galois
image has trivial centralizer in \(\PGL_2(\Fp)\). To see this,
suppose a nonidentity projective element centralizes it.
A representative with distinct eigenvalues gives an unordered
pair of eigenlines invariant under both the Galois image and
the coefficient Frobenius. The unique projective involution
fixing both individually is then defined over \(\Fp\) and
centralizes the image. This case was excluded. A representative
with repeated eigenvalue is a nontrivial unipotent up to scalar.
Its projective centralizer consists of translations in a
suitable coordinate. Their representatives all have square
determinant. This is impossible for the full image because
the cyclotomic character over \(\Q\) surjects onto
\(\Fp^\times\).

For the non-geometrically-isogenous pairs, those with special
partner have already been removed by the same involution
argument. Proposition~\ref{primebound} bounds \(p\) by a
fixed power of \(\log X\) for the remaining pairs.
Theorem~\ref{large}, with the height exponent enlarged to
absorb the factor \(1728\) and the first height, excludes
all their first coordinates for \(p\) above a suitable
cutoff, at cost \(O_{B,\ep}(X^\ep)\). Under \eqref{assumption}
the estimate following \eqref{absorb} supplies an absolute
choice of height exponent for this step.

Now assume there is a congruence at one of the remaining
invariants. The curves are geometrically isogenous. Let
\(f\) generate \(\Hom_{\Qbar}(E,E')\). As in
Section~\ref{assembly} its kernel is cyclic and rational
and every prime divisor of its degree is at most \(163\).
This includes the case of an isomorphism with trivial kernel.
Enlarge \(p_1\) to at least \(163\). The reduction \(f[p]\)
is invertible and is projectively Galois fixed because the
action on \(f\) is through signs. By triviality of the
projective centralizer it gives the unique projective
congruence. Twisting by the sign character of \(f\) makes it
a rational isogeny.

In the linear case the given map is \(a f[p]\) for some
\(a\in\Fp^\times\). Galois equivariance implies that the
character on \(f\) is trivial since the two signs are distinct
modulo \(p\). Thus \(f\) is rational. Multiplying it by any
positive integer representing \(a\) realizes the given
linear map, proving both assertions.
\end{proof}

\end{document}